\documentclass[11pt]{amsart}
\usepackage[T1,OT1]{fontenc}
\usepackage[a4paper,top=3.4cm,bottom=3.1cm,left=2.7cm,right=2.7cm]{geometry}
\usepackage{amssymb,mathtools,bm,microtype}
\usepackage[shortlabels]{enumitem}
\usepackage[colorlinks=true,citecolor=red,linkcolor=blue,urlcolor=blue,pdfauthor={Mingfang Ji, Tao Xie, Wei Yang},pdftitle={Primitive representatives of shift equivalence classes over real subrings}]{hyperref}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}

\title{Primitive representatives of shift equivalence classes over real subrings}

\author{Mingfang Ji}
\address{College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China}
\address{Beijing Tongming Lake Information Technology Application Innovation Center, Beijing, China}
\address{Institute of Systems for Advanced Computing, Fudan University, Shanghai, China}
\email{26113050055@m.fudan.edu.cn}

\author{Tao Xie}
\address{Key Laboratory of High Confidence Software Technologies (Peking University), Ministry of Education, China}
\address{School of Computer Science, Peking University, Beijing, China}
\address{College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China}
\address{Institute of Systems for Advanced Computing, Fudan University, China}
\address{Shanghai Institute of Systems for Open Computing, China}
\address{School of Computer Science and Engineering, Southeast University, Nanjing, China}
\email{taoxie@pku.edu.cn}

\author{Wei Yang}
\address{College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China}
\address{Beijing Tongming Lake Information Technology Application Innovation Center, Beijing, China}
\address{Institute of Systems for Advanced Computing, Fudan University, Shanghai, China}
\email{yang{\fontencoding{T1}\selectfont\textunderscore}wei@fudan.edu.cn}

\thanks{The authors are listed in alphabetical order.}
\thanks{Mingfang~Ji is affiliated with College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China; Beijing Tongming Lake Information Technology Application Innovation Center, Beijing, China; and Institute of Systems for Advanced Computing, Fudan University, Shanghai, China. Tao~Xie is affiliated with Key Laboratory of High Confidence Software Technologies (Peking University), Ministry of Education, China; School of Computer Science, Peking University, Beijing, China; College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China; Institute of Systems for Advanced Computing, Fudan University, China; Shanghai Institute of Systems for Open Computing, China; and School of Computer Science and Engineering, Southeast University, China. Wei~Yang is affiliated with College of Computer Science and Artificial Intelligence, Fudan University, Shanghai, China; Beijing Tongming Lake Information Technology Application Innovation Center, Beijing, China; and Institute of Systems for Advanced Computing, Fudan University, Shanghai, China.}
\date{\today}

\begin{document}

\begin{abstract}
We prove the weak and strong forms of the Boyle--Handelman Generalized Spectral Conjecture for every unital subring $S$ of $\mathbb{R}$. Given a square matrix $B$ over $S$ satisfying the Perron and trace conditions, we construct a primitive matrix over $S$ strongly shift equivalent to $B$ over $S$. Except in the integral case with Perron root one, we combine a scalar return series with a polynomial approximation of the matrix pencil. Writing $p(t)=\det(I-tB)$, we find unimodular polynomial matrices $U_L,V_L$ for which $U_L(I-tB)V_L$ converges to $\operatorname{diag}(p,1,\ldots,1)$ in a weighted coefficient norm. The resulting delay graph preserves the polynomial presentation, and a block companion argument gives the strong equivalence. Over the integers we use holomorphic interpolation with integral Taylor coefficients for Perron root greater than one and a rank-one idempotent for Perron root one. For integral $2\times 2$ matrices satisfying these conditions and having irrational eigenvalues, a direct construction gives an order bound of $O(\sqrt{b}\log(2b))$, where $b=|\det B|$. The main theorem and the quadratic order bound have been formalized in Lean~4.
\end{abstract}

\maketitle
\tableofcontents

\section{The realization problem}\label{sec:introduction}

The nonzero spectrum of a matrix need not determine the smallest order of a nonnegative matrix in its integral shift equivalence class. For instance, the matrices
\[
 C=\begin{pmatrix}1&11\\1&0\end{pmatrix},\qquad
 B_0=\begin{pmatrix}2&3\\3&-1\end{pmatrix}
\]
have the same characteristic polynomial $z^2-z-11$. The matrix $C$ is primitive, while the smallest nonnegative matrix in the integral shift equivalence class of $B_0$ has order four (\cite[p.~147]{BH93}, \cite[Example~7]{Liu26} and Section~\ref{sec:examples}). The Generalized Spectral Conjecture asks whether the spectral conditions still suffice for a primitive representative when the order is unrestricted and the equivalence class is prescribed.

Let $S\subseteq\R$ be a unital subring, endowed with the order inherited from $\R$. For a finite square matrix $B\in M_\ell(S)$, put $p(t)=\det(I-tB)$ and $T_n=\operatorname{tr}(B^n)$ ($n\ge1$). Eigenvalues are counted over $\C$ with algebraic multiplicity. A \emph{primitive} matrix over $S$ is a finite square matrix $A\in M_N(S)$ of order $N\ge1$ with nonnegative entries and an entrywise positive power $A^k>0$ ($k\ge1$). Two finite square matrices $A,B$ over $S$ are \emph{shift equivalent over $S$} if there exist rectangular matrices $X,Y$ over $S$ and an integer $d\ge1$ (the \emph{lag}) satisfying
\[
 AX=XB,\qquad YA=BY,\qquad XY=A^d,\qquad YX=B^d.
\]
They are \emph{strongly shift equivalent over $S$} if they are joined by finitely many elementary steps $MN\leftrightarrow NM$ with rectangular matrices $M,N$ over $S$; each elementary step is a lag-one shift equivalence, so strong shift equivalence implies shift equivalence. The corresponding relations over the nonnegative integers go back to Williams \cite{Wil73}. Here the connecting matrices are over $S$ and may have entries of either sign. We allow a change of matrix size. Write $\mu_{\mathrm M}$ for the M\"obius function.

\begin{theorem}[Generalized Spectral Conjecture]\label{thm:main}
Let $S\subseteq\R$ be a unital subring and let $B\in M_\ell(S)$. The following three statements are equivalent:
\begin{enumerate}[\rm (i)]
\item $B$ is strongly shift equivalent over $S$ to a primitive matrix over $S$;
\item $B$ is shift equivalent over $S$ to a primitive matrix over $S$;
\item the nonzero spectrum of $B$ is nonempty and admits a simple positive eigenvalue $\rho$ strictly greater in modulus than every other eigenvalue, and moreover
\begin{itemize}
\item when $S\ne\Z$, one has $T_n\ge0$ for all $n\ge1$ and $T_n>0\Longrightarrow T_{mn}>0$ for all $m,n\ge1$;
\item when $S=\Z$, one has $\sum_{e\mid n}\mu_{\mathrm M}(n/e)T_e\ge0$ for all $n\ge1$.
\end{itemize}
\end{enumerate}
\end{theorem}

Boyle and Handelman formulated the equivalence of (ii) and (iii) in \cite[p.~253]{BH91} and \cite[p.~124]{BH93}. Their strong form, the equivalence of (i) and (iii), is recorded in \cite[Section~8.4]{Boy93}. For a given matrix over $S$ the coefficient condition in the spectral formulation is automatic, since $p\in S[t]$. The positive eigenvalue in (iii) forces $\ell\ge1$.

\begin{proof}[Proof of necessity $\text{(i)}\Longrightarrow\text{(ii)}\Longrightarrow\text{(iii)}$]
The implication $\text{(i)}\Longrightarrow\text{(ii)}$ is immediate because an elementary step $MN\leftrightarrow NM$ gives a lag-one shift equivalence ($X=M$, $Y=N$), and composing shift equivalences adds their lags.

Suppose now that $A\in M_N(S)$ is primitive and shift equivalent over $S$ to $B\in M_\ell(S)$ via $AX=XB$, $YA=BY$, $XY=A^d$, $YX=B^d$. Extending scalars to $\C$, choose $m\ge\max(N,\ell)$ so that $\C^N=\operatorname{im}A^m\oplus\ker A^m$ and $\C^\ell=\operatorname{im}B^m\oplus\ker B^m$ are the Fitting decompositions of $A$ and $B$. Since $AX=XB$ and $YA=BY$, $X$ maps $\operatorname{im}B^m$ into $\operatorname{im}A^m$ and $Y$ maps $\operatorname{im}A^m$ into $\operatorname{im}B^m$. On these invariant subspaces $A$ and $B$ restrict to invertible operators $A_{\mathrm{inv}}$ and $B_{\mathrm{inv}}$, and $XY=A^d$, $YX=B^d$ show that $X|_{\operatorname{im}B^m}$ is an isomorphism intertwining $A_{\mathrm{inv}}$ with $B_{\mathrm{inv}}$. Hence $A$ and $B$ have the same nonzero eigenvalues with the same algebraic multiplicities (indeed the same nonzero Jordan blocks), and in particular $\operatorname{tr}(A^n)=\operatorname{tr}(B^n)$ for all $n\ge1$.

By the Perron--Frobenius theorem applied to the primitive real matrix $A$, its spectral radius $\rho>0$ is a simple eigenvalue strictly exceeding all other eigenvalues in modulus, giving the spectral condition of~(iii). Since $A$ has nonnegative entries, $T_n=\operatorname{tr}(A^n)\ge0$ for all $n\ge1$; if $T_n>0$, some diagonal entry $(A^n)_{ii}$ is strictly positive, whence $T_{mn}\ge(A^{mn})_{ii}\ge((A^n)_{ii})^m>0$ for every $m\ge1$. Finally, when $S=\Z$, view $A\in M_N(\Z_{\ge0})$ as the adjacency matrix of a finite directed multigraph. Then $T_n$ counts closed walks of length $n$ with a distinguished starting edge. Partitioning these walks according to their least cyclic period $e\mid n$ yields $T_n=\sum_{e\mid n}c_e$, where $c_e\ge0$ is the number of closed walks of length $e$ having least period $e$. M\"obius inversion gives $\sum_{e\mid n}\mu_{\mathrm M}(n/e)T_e=c_n\ge0$ for every $n\ge1$.
\end{proof}

\subsection*{Related work}

The ordinary spectral problem asks for a primitive matrix with a prescribed nonzero spectrum. Kim, Ormes and Roush \cite{KOR00} solved the integral case. Goel \cite{Goel26a} uses polynomial peeling and subdivision with shared auxiliary vertices to treat the ordinary problem over dense unital subrings of $\R$. In the generalized problem the input also specifies the shift equivalence class. Boyle and Handelman \cite[Theorem~3.3]{BH93} treated, in particular, integral matrices whose nonzero eigenvalues are integers. Over dense subrings they obtained strictly positive representatives for matrices of positive trace satisfying the spectral conditions when the spectrum is real or when the nonzero part has a single Jordan block for each eigenvalue \cite[Corollary~3.6 and Theorem~3.7]{BH93}. Goel \cite{Goel26b} treats cyclic shift equivalence modules over dense subrings and several repeated-block cases over real subfields. Theorem~\ref{thm:main} applies to every unital real subring and puts no further restrictions on the Jordan blocks associated with the nonzero eigenvalues.

Over $\Z$, shift equivalence already implies strong shift equivalence for the same pair of matrices \cite[Proposition~2.4]{BH93}. Over a dense subring, Boyle and Schmieding \cite[Theorem~1.1 and Appendix~A]{BS16} show that a matrix shift equivalent to a primitive matrix is strongly shift equivalent to a possibly different primitive matrix. Together these results identify the weak and strong conjectures as existence statements. Here we construct a specific primitive graph and prove strong shift equivalence for its adjacency matrix over the original ring.

Boyle and Schmieding discuss both conjectures in \cite[Section~4.5.11]{BS24}. Problem~4.11.6 in the arXiv version asks for an integral shift equivalence in the quadratic case. Liu \cite{Liu26} gives a solution and a Lean formalization. Our construction in Section~\ref{sec:quadratic-direct} uses at most one auxiliary stage and gives an explicit $O(\sqrt b\log(2b))$ bound on the order, where $b$ is the absolute determinant of the input matrix.

\subsection*{Outline of the construction}

The main difficulty is to make the entries nonnegative while retaining the class of the given matrix pencil. We describe the construction outside the integral case $\rho=1$. Section~\ref{sec:scalar} constructs a scalar return series $1-p/D$ whose coefficients have a uniform positive lower bound after exponential rescaling and removal of a finite initial segment. Section~\ref{sec:normalization} uses polynomial row and column operations to approximate $\operatorname{diag}(p,1,\ldots,1)$ by matrices $P_L=U_L(I-tB)V_L$. For integral matrices with $\rho>1$, the key step is interpolation by a zero-free holomorphic function with integral Taylor coefficients.

Sections~\ref{sec:mixing} and~\ref{sec:assembly} combine these constructions. The lower bound absorbs the approximation error in the tail, while agreement through degree $L$ preserves the initial coefficients. The resulting return matrix gives a finite graph with a shared chain of auxiliary vertices. Eliminating these vertices over $S[t]$ recovers the polynomial presentation of $I-tB$. A block companion argument in Section~\ref{sec:laurent} then gives strong shift equivalence. The same section treats the integral case $\rho=1$. Section~\ref{sec:examples} gives families with sharp minimum orders and explicit matrices for several realizations.

\subsection*{Formal verification}
We have formalized both directions of Theorem~\ref{thm:main}, the supporting results listed in Appendix~\ref{app:lean}, the quadratic order bound and the realization certificates in Section~\ref{sec:examples} in Lean~4 \cite{dMU21} with Mathlib \cite{TMC20}. The \href{https://github.com/intern233/generalized-spectral-conjecture/blob/aaf173081907823491d11dd5ec3c7cd6a3609144/GeneralizedSpectralConjecture/PaperStatements.lean}{public theorem index} in the \mbox{\href{https://github.com/intern233/generalized-spectral-conjecture/tree/aaf173081907823491d11dd5ec3c7cd6a3609144}{GitHub repository}} \cite{GSC26} includes \path{PaperStatements.theorem_1_1_iff} for the full equivalence. Appendix~\ref{app:lean} matches the paper to the Lean declarations and gives verification instructions.

\section{A scalar renewal series with a dominant simple pole}\label{sec:scalar}

The factorization $p=(1-R_*)\prod_i(1-h_i)$ has the form used by Kim, Ormes and Roush \cite{KOR00} for the integral spectral problem. For related cycle factorizations, truncated logarithms and coefficient estimates over dense subrings, see Goel \cite[Lemmas~2.2 and~2.3 and Proposition~2.4]{Goel26a}. For the matrix construction we need quantitative control of the coefficients of $R_*$ and of the series obtained by multiplying it by successive partial products. These estimates allow the perturbation in Section~\ref{sec:mixing} and the common chain of stages in Section~\ref{sec:assembly}.

Let $B$ be an $\ell\times\ell$ matrix over a unital subring $S\subseteq\R$, let $\lambda_1,\ldots,\lambda_k$ be its nonzero eigenvalues, with multiplicity, and suppose that $\lambda_1=\rho>0$ is simple and strictly dominates the others in modulus. Put
\[
 p(t)=\det(I-tB),\qquad a=\max_{2\le i\le k}|\lambda_i|/\rho,
\]
where the empty maximum is zero. Assume the trace conditions of Theorem~\ref{thm:main}. In the integer case this section treats $\rho>1$.

\begin{proposition}\label{prop:scalar-renewal}
If $S$ is dense in $\R$, choose $a<\beta<1$. If $S=\Z$ and $\rho>1$, choose $\max(a,\rho^{-1/2})<\beta<1$. For each integer $N_0\ge1$ there are integers $N\ge N_0$, $m\ge1$ and polynomials $h_1,\ldots,h_m\in tS[t]$ with nonnegative coefficients such that, on writing
\[
 D(t)=\prod_{i=1}^m(1-h_i(t)),\qquad R_*(t)=1-\frac{p(t)}{D(t)},
\]
the following conclusions hold.
\begin{enumerate}
\item The first $m-1$ factors have $h_i$ a positive monomial. The coefficients of $h_m$ are positive on a consecutive interval $N+1,\ldots,2N+1$ and are zero elsewhere.
\item $R_*(0)=0$ and its coefficients vanish through degree $N$. Every coefficient in degree greater than $N$ is strictly positive.
\item $D$ has a simple positive zero $\delta$, its unique zero of smallest modulus, with
\[
 1/\rho<\delta<1/(\rho\beta).
\]
Put $\mu=\delta^{-1}$. The coefficients of $D^{-1}$ are bounded by $C\mu^n$ in degree $n$, and $[t^n]R_*/\mu^n$ tends to a positive constant. The same positive-limit assertion holds after multiplying $R_*$ by any proper prefix $\prod_{i=1}^j(1-h_i)$, $0\le j<m$.
\end{enumerate}
\end{proposition}

\begin{proof}
Use $x=\rho t$, $f(x)=p(x/\rho)$ and $s_n=\sum_{i=1}^k(\lambda_i/\rho)^n=\rho^{-n}T_n$. In the dense case $T_n\ge0$ by hypothesis, and in the integer case $T_n=\sum_{d\mid n}(\sum_{e\mid d}\mu_{\mathrm M}(d/e)T_e)\ge0$ by M\"obius inversion; hence $0\le s_n\le k$ and $|s_n-1|\le(k-1)a^n$. A series $v(x)$ satisfies $v(\rho t)\in S[[t]]$ if and only if $[x^j]v\in\rho^{-j}S$ for every $j\ge0$. Products and formal inversion at constant coefficient one preserve this requirement.

We first construct a finite product $H(x)=\prod_{d\le N,u}(1-w_{du}x^d)$ whose logarithmic coefficients $c_n=-n[x^n]\log H$ satisfy $c_n=s_n$ for $n\le N$, and whose remaining $c_n$ are uniformly small. Here $u$ counts the monomials of a given degree, with repetition.

Suppose $S$ is dense. Choose $0<\eta<\beta^2$ so small that $kn\eta^{n/2}<s_n$ whenever $n\ge2$ and $s_n>0$. This is possible because $s_n\to1$ (so only finitely many $s_n$ lie below $1/2$, whence the strictly positive values of $s_n$ have positive infimum) and $\sup_{n\ge2}n\eta^{n/2}\to0$ as $\eta\downarrow0$. Require $w_{du}\le\eta^d$ and $d\sum_u w_{du}\le s_d$. At degree $n$, the previous factors contribute
\[
 c_n^{<}=\sum_{\substack{d\mid n\\d<n}}d\sum_u w_{du}^{n/d}
 \le \sum_{\substack{d\mid n\\d<n}}s_d\eta^{n-d}
 \le kn\eta^{n/2}.
\]
If $s_n=0$, every divisor $d$ of $n$ has $s_d=0$ by the trace condition, so $c_n^{<}=0$. If $s_n>0$, then $c_n^{<}<s_n$, including at $n=1$ where the sum is empty. The previously constructed product $H_{<n}$ agrees with $f$ through degree $n-1$ by equality of logarithmic coefficients, so $H_{<n}/f=1+[x^n](H_{<n}-f)x^n+O(x^{n+1})$ and taking logarithms yields
\[
 W_n=(s_n-c_n^{<})/n=[x^n](H_{<n}-f)\in\rho^{-n}S.
\]
When $W_n>0$, write it as a finite sum of positive elements of $\rho^{-n}S$ of size at most $\eta^n$: take integer copies of a sufficiently small positive group element and, if necessary, their positive remainder. These summands give the weights in degree $n$. If $W_n=0$ use no summands. This proves the induction through $N$. For $n>N$ the same proper-divisor estimate gives $c_n\le kn\eta^{n/2}$, uniformly in $N$.

Suppose $S=\Z$ and $\rho>1$. Define $T_n=\operatorname{tr}(B^n)$ and $\pi_d=d^{-1}\sum_{j\mid d}\mu_{\mathrm M}(d/j)T_j$, where $\mu_{\mathrm M}$ is the M\"obius function. These numbers are nonnegative by hypothesis and integral. Indeed, inductively, in the variable $t$ the integer polynomial $\prod_{d<n}(1-t^d)^{\pi_d}$ agrees with $p$ through degree $n-1$, and its degree-$n$ coefficient minus that of $p$ equals $(T_n-\sum_{d\mid n,\,d<n}d\pi_d)/n=\pi_n$. Both coefficient identities follow by logarithmic differentiation. Take $\pi_d$ copies of $w_{du}=\rho^{-d}$ for $d\le N$. Then $c_n=s_n$ through $N$. For $n>N$, every contributing divisor $d\mid n$ with $d\le N$ satisfies $d\le n/2$ and contributes $d\pi_d\rho^{-n}$ to $c_n$; since $d\pi_d\le T_d\le k\rho^d$ by M\"obius inversion and nonnegativity, each summand satisfies $d\pi_d\rho^{-n}\le k\rho^{d-n}\le k\rho^{-n/2}$, giving $c_n\le kn\rho^{-n/2}$. In this case put $\eta=\rho^{-1}$, so that $w_{du}=\eta^d$ and $\sqrt\eta<\beta$.

In either case let
\[
 G=\exp\left(\sum_{j=1}^N\frac{x^j}{j}\right),\quad F=(1-x)G,\quad
 b=1-F,\quad E=\frac{f}{HF}=1+e.
\]
The identity $b'=x^NG$ gives $b\ge0$ coefficientwise, $b_n=0$ for $n\le N$, and $b_n=1/n$ for $N<n\le2N+1$, since $G$ agrees with $(1-x)^{-1}$ through degree $N$. Write $\|v\|_{1/\beta}=\sum_{j\ge0}|[x^j]v|\beta^{-j}$ when the sum is finite. Then
\[
 \log E=-\sum_{n>N}(s_n-1-c_n)\frac{x^n}{n},\qquad
 \|\log E\|_{1/\beta}\le
 k\sum_{n>N}\left(\frac{(a/\beta)^n}{n}+(\sqrt\eta/\beta)^n\right).
\]
The logarithmic identity is formal, and the estimate applies after cancellation. This bound tends to zero independently of the choices in $H$. The weighted sum norm is submultiplicative, so $\|e\|_{1/\beta}\le\exp(\|\log E\|_{1/\beta})-1$ and $e_n=0$ for $n\le N$. Take $N$ large enough that $\|e\|_{1/\beta}<1/4$ and $2\beta^n<1/(2n)$ for all $n>N$.

Write $I_N=\{N+1,\ldots,2N+1\}$. For each $j\in I_N$ choose
\[
 Q_j\in\rho^{-j}S,\qquad \beta^j<Q_j<2\beta^j.
\]
Density suffices in the first case. In the integer case the permitted mesh is $\rho^{-j}$ and $(\rho\beta)^j\to\infty$, so increasing $N$ first ensures the same choice. Put $Q=\sum_{j\in I_N}Q_jx^j$ and $V=(b-Q)/(1-Q)$. Both $b-Q$ and $V$ are coefficientwise nonnegative; on $I_N$ one has $b_j-Q_j>\beta^j$. The identity $V=b-Q+QV$ implies $V_n\ge Q_jV_{n-j}$ for every $j\in I_N$ and $n\ge j$. Every $s>N$ is a sum of members of $I_N$: if $s>2N+1$, subtract $N+1$ and use induction. Applying the recurrence successively to one such decomposition shows
\[
 V_n\ge\beta^n\quad(n>N),\qquad
 V_n\ge\beta^s V_{n-s}\quad(n\ge s>N).
\]
For the first inequality stop at the last summand where $b_j-Q_j$ supplies the seed. For the second use all summands. Since $F/(1-Q)=1-V$, the desired formal return reads
\[
 1-\frac{f}{H(1-Q)}=V-e+Ve.
\]
For $n>N$, $|e_n|\le\beta^n\|e\|_{1/\beta}\le V_n\|e\|_{1/\beta}$. Also $\sum_{s>N}|e_s|V_{n-s}\le V_n\|e\|_{1/\beta}$, where negative indices are zero. The error in degree $n$ is therefore at most $2V_n\|e\|_{1/\beta}<V_n$. Degrees up to $N$ vanish exactly.

The polynomial $Q$ satisfies $Q(1)<\sum_{j\in I_N}2\beta^j<\sum_{j\in I_N}\frac{1}{2j}\le\frac{1}{2}<1$ and $Q(1/\beta)>\sum_{j\in I_N}1=N+1>1$. There is a unique positive $y\in(1,1/\beta)$ with $Q(y)=1$, and $Q'(y)>0$. The triangle inequality excludes smaller-modulus zeros of $1-Q$. Equality on $|x|=y$ would require $(x/y)^j=1$ for every $j\in I_N$; consecutive degrees force $x=y$. Zeros of $H$ have modulus at least $1/\eta>y$. Moreover $f(y)<0$: its Perron factor is negative, each other real factor is positive, and conjugate pairs have positive products. All short factors of $H$ are positive at $y$. In particular the coefficient of $(1-x/y)^{-1}$ in $1-f/(H(1-Q))$ is $-f(y)/(H(y)yQ'(y))>0$. Multiplying by any prefix of the short factors, including the empty and full prefixes, preserves this sign because each short factor is positive at $y$. A partial fraction expansion now gives the coefficient limits in the statement, because all other poles have strictly larger modulus. The same expansion gives the bound for $D^{-1}$. Returning to $t$, put $D(t)=H(\rho t)(1-Q(\rho t))$. Its unique zero of smallest modulus is $\delta=y/\rho$, which is a simple pole of both $D^{-1}$ and $R_*$. Thus $\mu=\rho/y$.
\end{proof}

\begin{lemma}[Finite polynomial tails]\label{lem:scalar-peeling}
Keep these $m$ factors and write $D_j=\prod_{i=1}^j(1-h_i)$, $D_0=1$. Let $U\in tS[[t]]$ have nonnegative coefficients, with $D_mU$ a polynomial and $D_jU$ eventually strictly positive coefficientwise for $0\le j<m$. Then there are nonnegative polynomials $P_0,\ldots,P_m$ with
\[
 U=P_0+\sum_{i=1}^m P_i/D_i,\qquad
 P_i\in t^{i+1}S[t]\ (1\le i\le m),\qquad P_m\ne0.
\]
If $U$ vanishes through a specified degree, so does $P_0$.
\end{lemma}

\begin{proof}
Start with $U_0=U$. At stage $i$ truncate $U_{i-1}$ through degree $K_i>m$ to obtain $P_{i-1}$, and put $U_i=(1-h_i)(U_{i-1}-P_{i-1})$. Inductively $U_{i-1}-D_{i-1}U$ is a polynomial. Hence $(1-h_i)U_{i-1}$ is eventually strictly positive when $i<m$ and is a polynomial when $i=m$. Choose $K_i$ beyond every negative coefficient of this series. The new $U_i$ vanishes through degree $K_i$. In higher degrees its coefficients equal those of $(1-h_i)U_{i-1}+h_iP_{i-1}$ and are nonnegative. For $i<m$ the series $U_i$ is eventually strictly positive. At the last stage also take $K_m$ large enough that $[t^n]U_{m-1}>0$ for every $n>K_m$. Then $U_m$ is a polynomial with $[t^{K_m+1}]U_m=[t^{K_m+1}]U_{m-1}>0$, since $h_m(0)=0$. Set $P_m=U_m$ and substitute the recurrences backwards. The choice $K_i>m$ gives the required divisibility of $P_i$ even if some intermediate $P_i$ is zero.
\end{proof}

\section{Polynomial normalization of a matrix pencil}\label{sec:normalization}

Let $S$ be a unital subring of $\R$, $B\in M_\ell(S)$, and $p(t)=\det(I-tB)$. Suppose that $B$ has a simple positive eigenvalue $\rho$ whose modulus strictly exceeds that of every other eigenvalue. Let $\sigma$ be the maximum modulus of the other eigenvalues, with value zero if the set is empty. In this section $\delta$ is any real number with $1/\rho<\delta$ and $\delta\sigma<1$. Thus $\delta$ may be the pole radius of Proposition~\ref{prop:scalar-renewal}. We impose the additional condition $\delta<1$ when $S=\Z$. For a scalar power series write
\[
 \|f\|_{\delta}=\sum_{j\ge0}|[t^j]f|\,\delta^{j}.
\]
For matrices we use the sum of the entry norms, which is submultiplicative. Write $H=\operatorname{diag}(p,1,\ldots,1)$.

\begin{proposition}\label{prop:polynomial-normalization}
There are sequences $(U_L)_{L\ge1},(V_L)_{L\ge1}$ in $\mathrm{GL}_{\ell}(S[t])$, each term a finite product of polynomial shears and invertible constant matrices in $\mathrm{GL}_\ell(S)$, such that, on putting $P_L=U_L(I-tB)V_L$, one has
\[
 P_L\equiv H\pmod{t^{L+1}},\qquad
 \lim_{L\to\infty}\|P_L-H\|_{\delta}=0,\qquad \det P_L=p.
\]
\end{proposition}

A unital subring $S$ of $\R$ other than $\Z$ is dense. Indeed, a nonintegral element, after subtraction of an integer and possibly a change of sign, gives $x\in S$ with $0<x<1$. The successive additive subgroups $x^j\Z\subset S$ approximate every real number. We treat the two cases separately. For $r>0$ put
\[
 \mathcal A_r(S)=\{f\in S[[t]]:\ f\text{ is holomorphic on a neighborhood of }\{|t|\le r\}\}.
\]
If $f\in\mathcal A_r(S)$ is zero-free on the closed disk and its constant term is a unit in $S$, then $1/f\in\mathcal A_r(S)$. This follows both from holomorphic inversion and from formal recursion at zero. In both cases below we choose $r>\delta$, and obtain the exact matrix $H$ by a finite product of elementary row and column operations over $\mathcal A_r(S)$ and constant unimodular transformations. The polynomial conclusion then follows by a common truncation argument.

\subsection{Dense subrings}

Choose $\delta<r<1/\sigma$, omitting the upper bound when $\sigma=0$. In a real basis, $B$ is upper block triangular with the Perron eigenvalue first and with one- or two-dimensional diagonal blocks. For a conjugate pair $a\pm ib$ one may take a block with both diagonal entries equal to $a$. The proper trailing principal submatrices of this representative all have spectral radius at most $\sigma$. In fact, any cut either respects the blocks or splits one two-dimensional block, in which case the remaining diagonal entry of that block is $a$ with $|a|\le\sqrt{a^2+b^2}\le\sigma$. Scale the first basis vector to make the determinant of the change of basis one. This scaling does not change a proper trailing block. If $\ell=1$ there is nothing to prove.

The elementary transvections generate $\mathrm{SL}_{\ell}(\R)$ for $\ell\ge2$. Approximating the finitely many parameters of a factorization of this basis change by elements of $S$ gives $W\in\mathrm{SL}_{\ell}(S)$ for which every proper trailing principal submatrix of $W^{-1}BW$ has spectral radius less than $1/r$. This uses continuity of the spectral radius for a finite collection of matrices. Set $M=I-tW^{-1}BW$. Let $D_j$ be its trailing principal minor of order $j$, with $D_0=1$. For $1\le j<\ell$ the minor $D_j$ has constant term one and no zero in $|t|\le r$. Thus $D_j$ and its inverse belong to $\mathcal A_r(S)$.

Starting at the lower right corner, eliminate its column and row by elementary operations. At step $j$, the pivot is $D_j/D_{j-1}$, by the determinant formula for the Schur complement, so the first $\ell-1$ pivots are units of $\mathcal A_r(S)$. The resulting diagonal matrix has determinant $p$. Each unit pivot $u$ in a nonfirst position can be made one by multiplying its row by $u^{-1}$ and the first row by $u$. These simultaneous scalings are elementary products. Indeed, with $E_{ij}(s)=I+se_{ij}$, the two-dimensional product
\[
 E_{12}(u)E_{21}(-u^{-1})E_{12}(u)=\begin{pmatrix}0&u\\-u^{-1}&0\end{pmatrix}
\]
gives $\operatorname{diag}(u,u^{-1})$ upon multiplication by the inverse of the same product at $u=1$. This yields $H$ by the asserted operations, including the constant conjugation by $W$.

\subsection{Integer coefficients}

In this subsection choose
\[
 \delta<r<\min(1,1/\sigma),
\]
with the same convention if $\sigma=0$. The disk then contains precisely one zero of $p$, namely $1/\rho$, and this zero is simple. Put $\mathcal A=\mathcal A_r(\Z)$. The following interpolation result provides the arithmetic row operations we require.

\begin{lemma}\label{lem:integer-unit-interpolation}
Let $z_1,\ldots,z_s$ be distinct nonzero points of the open unit disk with positive multiplicities $m_i$. Suppose that the points and multiplicities are invariant under complex conjugation. At $z_i$ prescribe a Taylor jet through order $m_i-1$, compatibly with conjugation. Assume that its value is nonzero at every point and positive at every real point. For each $N\ge1$ there is a holomorphic zero-free function $U$ on the open unit disk with the prescribed jets, integer Taylor coefficients at zero, and $U=1+O(t^N)$ there.
\end{lemma}

\begin{proof}
If there are no points, take $U=1$. Otherwise put $g=\prod_i(t-z_i)^{m_i}\in\R[t]$, $d=\deg g$, $J=\R[t]/(g)$, and $\theta=t\bmod g$. Give the finite-dimensional real algebra $J$ any submultiplicative norm. Since every $z_i\ne0$, we have $g(0)\ne0$, so $\theta$ is invertible in $J$, and $\theta^n\to0$. To see the latter assertion one may use the jet coordinates after extension to $\C$. Each coordinate of $\theta^n$ is bounded by a fixed polynomial in $n$ times a power of $\max_i|z_i|<1$. The prescribed jets specify an invertible element $h\in J$. It has a logarithm $b\in J$. In each real local factor use the real logarithm of its positive residue and the finite logarithm of its remaining unipotent part. In each conjugate pair use conjugate choices of the complex logarithm and the same nilpotent expansion.

For $n$ large and $0\le j<d$ define
\[
 v_{n,j}=\theta^{-n}\log(1-\theta^{n+j}).
\]
Here the logarithm is given by its convergent power series. Factoring out $-\theta^j$ in that series shows that $v_{n,j}\to-\theta^j$. As $1,\theta,\ldots,\theta^{d-1}$ are a real basis of $J$, the linear maps with columns $v_{n,0},\ldots,v_{n,d-1}$ and their inverses have uniformly bounded norm for large $n$.

Choose $n_0\ge N$ beyond this threshold and set $b_{n_0}=b$. At successive block starts $n=n_0,n_0+d,\ldots$, expand $\theta^{-n}b_n=\sum_{j=0}^{d-1}x_{n,j}v_{n,j}$. Round each $x_{n,j}$ to an integer $e_{n+j}$ and put
\[
 b_{n+d}=b_n-\sum_{j=0}^{d-1}e_{n+j}\log(1-\theta^{n+j}).
\]
Since $|x_{n,j}-e_{n+j}|\le1/2$, the element $\theta^{-(n+d)}b_{n+d}=\theta^{-d}\sum_j(x_{n,j}-e_{n+j})v_{n,j}$ is bounded independently of $n$. Uniform boundedness of the inverse basis maps now bounds all the integers $e_k$ after the initial block. Also $b_n\to0$, because $\theta^n\to0$. For large $k$, $\|\log(1-\theta^k)\|\le 2\|\theta^k\|$. The jet estimate above gives $\sum_k\|\theta^k\|<\infty$, so the series below converges absolutely. It follows that
\[
 b=\sum_{k\ge n_0}e_k\log(1-\theta^k).
\]

Set $U(t)=\prod_{k\ge n_0}(1-t^k)^{e_k}$. The logarithmic series for this product converges uniformly on every closed subdisk of the unit disk, since the exponents are bounded and $\sum_k |t|^k$ converges there. Its exponential is holomorphic and zero-free. Uniform convergence on compact sets also gives convergence of the finitely many derivatives at the nodes. The jet of the analytic logarithm $\log(1-t^k)$ at the nodes is $\log(1-\theta^k)$, by its power series. Hence $U$ has jet $\exp b=h$. Every Taylor coefficient at zero is already a coefficient of a finite product of integer power series, including when an exponent is negative. Its initial jet has the indicated order.
\end{proof}

\begin{lemma}\label{lem:integer-two-entry}
Suppose $f,g\in\mathcal A$ have no common zero on $|t|\le r$ and $f(0)=\pm1$. Elementary additions and signed interchanges applied to the column $(f,g)^{\mathsf T}$ produce a column with a unit entry of $\mathcal A$.
\end{lemma}

\begin{proof}
The zeros of $f$ in the disk form a finite set, excluding zero. If this set is empty then $f$ is a unit. Otherwise let $k$ be the number of its distinct real zeros in $[-r,r]$ and list them in increasing order. Between a consecutive pair mark an open interval precisely if $g$ has opposite signs at its endpoints. In each marked interval choose a smaller open interval that avoids zero. It contains the unique real zero of a polynomial $1-ct^M$, with $M$ a positive odd integer and $c\in\Z$. Indeed, for $0<a<b<1$, the interval $(b^{-M},a^{-M})$ contains arbitrarily many positive integers as $M$ increases through odd values. For an interval on the negative side apply the same observation after reflection and negate $c$. For each fixed $M$ a zero of $f$ forbids at most one $c$. Thus the selected factor can be chosen nonzero at every zero of $f$ in the disk.

Let $q_0$ be the product of one such factor for each marked interval, multiplied by an overall sign so that $g/q_0$ is positive at each real zero of $f$. Such a sign exists because every selected real zero is simple and there is exactly one at each required sign change. If $k=0$, take $q_0=1$. The polynomial $q_0$ has constant term $\pm1$ and at most $k-1$ real zeros if $k\ge1$. Apply Lemma~\ref{lem:integer-unit-interpolation} at all zeros of $f$ in the disk, with their multiplicities, to the jets of $g/q_0$. Let $U$ be the resulting unit. The quotient
\[
 q=(q_0U-g)/f
\]
is holomorphic on a neighborhood of the closed disk, since all the possible poles there are removable. It has integer Taylor coefficients at zero because $f(0)=\pm1$. The operation $g\gets g+qf$ therefore replaces the second entry by $q_0U$. This entry has constant term $\pm1$ and has no common zero with $f$. If $q_0$ is constant, $q_0U$ is a unit. Otherwise a signed interchange produces $(q_0U,-f)^{\mathsf T}$. Its new first entry $q_0U$ has constant term $\pm1$ and at most $k-1$ distinct real zeros in $[-r,r]$, since $U$ is zero-free on the open unit disk. Induction on $k$ therefore terminates, with $k=0$ covered by the constant case.
\end{proof}

We now reduce the integral pencil. The following argument applies to a matrix $M\in M_s(\mathcal A)$ with $M(0)\in\mathrm{GL}_s(\Z)$ and whose determinant has at most one zero on the closed disk, and any such zero is simple. We may multiply by a constant integral unimodular matrix to arrange $M(0)=I$. If $s\ge2$, choose a column nonzero at the zero of $\det M$, if there is one. This choice is possible since the rank at a simple determinant zero is $s-1$. Indeed, a rank drop of at least two makes every first cofactor vanish, and hence the derivative of the determinant vanishes. When there is no zero, select any column. This column is nowhere zero as a vector on the closed disk. A simultaneous permutation of rows and columns moves it to the last position. Its bottom entry $f$ satisfies $f(0)=1$.

Write $g_1,\ldots,g_{s-1}$ for the other entries of that column. We can make $g=g_1+\sum_{j=2}^{s-1}c_jg_j$ nonzero at every zero of $f$ by choosing constants $c_j\in\Z$. At each such zero the column is nonzero, so the forbidden choices form either an empty set or a proper affine subspace of $\R^{s-2}$ (taking real or imaginary parts when the zero is nonreal). A finite collection of proper affine subspaces cannot cover $\Z^{s-2}$. For example, each subspace is contained in the zero set of a nonzero affine polynomial, and their product cannot vanish on the whole integer lattice. For $s=2$ the sole remaining entry already suffices. These choices are made by adding integer multiples of rows to the first row. By Lemma~\ref{lem:integer-two-entry}, row operations on the two selected rows give a unit in the last column.

Move this unit $u$ to the bottom by a signed interchange. Use its inverse for row and column additions clearing the rest of the last column and row. The two-coordinate scaling described in the dense case makes the bottom diagonal entry one. The complementary block still has unimodular value at zero and its determinant has the same zeros with the same multiplicities. Induction therefore isolates $s-1$ identity entries. Applied to $M=I-tB$, the remaining entry is $p$ up to an overall sign, because every transformation has constant determinant $\pm1$. If needed, a constant sign change in the first row makes the entry exactly $p$. This proves the required analytic equivalence over $\mathcal A$.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:polynomial-normalization}]
In either case write the analytic equivalence as $U(I-tB)V=H$, with $U,V$ finite products of elementary shears and constant unimodular matrices. In each shear retain the Taylor polynomial of its parameter through degree $L$ and keep all constant transformations. The resulting products $U_L,V_L$ are unimodular over $S[t]$, since the inverse of each polynomial shear is the shear with the negative parameter. Their determinants equal those of $U,V$, respectively. The polynomial product therefore has determinant $p$ and agrees with $H$ through degree $L$. Each Taylor truncation converges to its analytic parameter in $\|\cdot\|_\delta$ by Cauchy's estimate on $|t|=r>\delta$. Continuity of each finite product for the submultiplicative norm gives the claimed convergence.
\end{proof}

\section{A nonnegative matrix of return series}\label{sec:mixing}

Fix the data of Proposition~\ref{prop:scalar-renewal} with $N\ge1$. We recall the properties used below. The scalar return series is
\[
 U=1-p/D,\qquad d_j=1-h_j,\quad D_j=\prod_{a=1}^{j}d_a,
 \qquad D_0=1,\quad D_m=D.
\]
Its coefficients are nonnegative, its constant is zero, and its unique pole of smallest modulus is a simple positive pole $\delta$. The polynomial $D$ has a unique zero of smallest modulus, also $\delta$, and this zero is simple. For $j<m$, $D_j(\delta)>0$. The polynomial $h_m$ has positive coefficients in two consecutive degrees. Each $h_j$ has nonnegative coefficients and zero constant. We work with the same-order polynomial matrices $P_L=U_L(I-tB)V_L$ produced by Proposition~\ref{prop:polynomial-normalization} (after enlarging $B$ by zero blocks---equivalently adjoining identity summands to $I-tB$---before normalization if desired), where $\ell$ denotes the size of $B$ and $P_*=\operatorname{diag}(p,1,\ldots,1)$. Thus each $P_L$ is unimodularly equivalent over $S[t]$ to $I-tB$ and satisfies
\begin{equation}\label{eq:graph-approximation}
 E_L=P_L-P_*=O(t^{L+1}),\qquad \max_{i,j}\sum_{n\ge0}|[t^n](E_L)_{ij}|\delta^n\longrightarrow0.
\end{equation}
For the integral construction we presently assume $\rho>1$, so $\delta<1$.

\begin{lemma}\label{lem:graph-mixing}
There are $T\in\mathrm{GL}_{\ell}(S[t])$ and a row $w=e_1^{\mathsf T}T^{-1}$, with $w_1=1$ and every $w_j$ a monomial $t^{a_j}$ of coefficient one, with the following property. Put
\begin{equation}\label{eq:graph-K}
 K=I-T P_L\operatorname{diag}(D^{-1},1,\ldots,1)T^{-1}.
\end{equation}
There are constants $c>0$ and $n_0$ such that for all sufficiently large $L$, $K$ has nonnegative Taylor coefficients, $K(0)=0$, and $[t^n]K_{ij}\ge c\delta^{-n}$ for every $i,j$ and $n\ge n_0$. In addition, $K_{ij}-w_jK_{i1}\in S[t]$ for every $i,j$, and $T$ may be chosen as a product of polynomial transvections and invertible constant matrices.
\end{lemma}

\begin{proof}
Partial fractions give $[t^n]U\sim c_*\delta^{-n}$ with $c_*>0$, by the simple dominant pole and eventual positivity. Thus for some $b,C>0$ and $n_1$,
\[
 U_n\ge b\delta^{-n}\quad(n\ge n_1),\qquad 0\le U_n\le C\delta^{-n}\quad(n\ge0),
\]
where $U_n=[t^n]U$ and we set $U_n=0$ for $n<0$. Upon replacing $P_L$ by $P_*$ in \eqref{eq:graph-K}, its right side becomes $Uuw$ with $u=Te_1$. If $\ell=1$, take $T=(1)$. For $\ell\ge2$ use the following constructions.

When $S$ is dense, choose a vector $u\in S^\ell$ of strictly positive entries summing to one: choose the first $\ell-1$ positive entries sufficiently small and take the remainder as the last entry. Choose $T$ with first column $u$ and remaining columns $e_j-e_\ell$ for $1\le j<\ell$. Adding the first $\ell-1$ rows to the last gives determinant $\pm1$, and $(1,\ldots,1)T=e_1^{\mathsf T}$. Then $w=(1,\ldots,1)$ and $(Uuw)_{ij}=u_iU$.

When $S=\Z$, let $a$ denote the column of $\ell-1$ copies of $t^h$ and let $b'=a^{\mathsf T}$. Use
\[
 T=\begin{pmatrix}1&-b'\\0&I\end{pmatrix}
    \begin{pmatrix}1&0\\a&I\end{pmatrix},\qquad
 u=\begin{pmatrix}1-(\ell-1)t^{2h}\\ a\end{pmatrix},\qquad w=(1,b').
\]
Choose $2h\ge n_1$ with $(\ell-1)C\delta^{2h}<b/2$. For $n<2h$ the coefficient of $(1-(\ell-1)t^{2h})U$ is $U_n$, and for $n\ge2h$ it is at least $(b/2)\delta^{-n}$. Every entry of $Uuw$ is this series or $U$, multiplied by one of finitely many monomials. In both cases all entries of $Uuw$ are nonnegative, are zero at zero, and have coefficients bounded below by $c_1\delta^{-n}$ past a common $n_0$, for some $c_1>0$.

The coefficients of $1/D$ are bounded in absolute value by $C_1\delta^{-n}$, by partial fractions. Therefore for an arbitrary entry $e$ of $E_L$,
\[
 |[t^n](e/D)|\le C_1\delta^{-n}\sum_{j\ge0}|[t^j]e|\delta^j.
\]
The same bound holds for $e$ without the denominator on taking $C_1\ge1$. Left and right multiplication by the fixed polynomial matrices $T,T^{-1}$ only multiply this estimate by a constant independent of $L$. By \eqref{eq:graph-approximation}, $K$ agrees with $Uuw$ through degree $L$, and past that degree the error in every entry is at most $(c_1/2)\delta^{-n}$ for large $L$. Taking $L\ge n_0$ proves the coefficient claims. Finally the only term that can have a denominator in \eqref{eq:graph-K} is $-(T P_L e_1)w/D$, so $K_{ij}-w_jK_{i1}$ is a polynomial since $w_1=1$.
\end{proof}

\section{One shared set of auxiliary vertices}\label{sec:assembly}

\begin{lemma}\label{lem:graph-assembly}
For a matrix $K$ as in Lemma~\ref{lem:graph-mixing} there are a matrix $G\in S[t]^{\ell\times\ell}$ and columns $H_j\in S[t]^\ell$ such that
\begin{equation}\label{eq:graph-return}
 K=G+\sum_{j=1}^m\frac{H_j w}{D_j}.
\end{equation}
All their coefficients are nonnegative, $G(0)=0$, every $H_j$ is divisible by $t^{j+1}$, and every entry of $H_m$ is nonzero.
\end{lemma}

\begin{proof}
Choose $k>m$ past the degrees of all polynomial differences $K_{ij}-w_jK_{i1}$. Let $V_i$ be the tail of $K_{i1}$ beyond degree $k$. Then $G^0_{ij}=K_{ij}-w_jV_i$ is precisely the Taylor polynomial of $K_{ij}$ through degree $k+a_j$, where $w_j=t^{a_j}$. Indeed the subtraction changes no coefficient through that degree, and the polynomial difference and $w_j(K_{i1}-V_i)$ vanish above it. Thus $G^0$ has nonnegative coefficients and zero constant.

The rational function $V_i$ satisfies $DV_i\in S[t]$ by \eqref{eq:graph-K} and the removal of a polynomial head. It has a simple pole at $\delta$ with positive coefficient of $(1-t/\delta)^{-1}$: this follows from the lower bound in Lemma~\ref{lem:graph-mixing} and the uniqueness of the smallest possible pole. Consequently $D_j V_i$ has eventually strictly positive coefficients for $0\le j<m$, since its pole coefficient is multiplied by $D_j(\delta)>0$. Also $D_m V_i$ is a polynomial.

Apply Lemma~\ref{lem:scalar-peeling} separately to each $V_i$. It gives nonnegative polynomials $Q_0,\ldots,Q_m$ in that row such that
\[
 V_i=Q_0+\sum_{j=1}^m Q_j/D_j,\qquad Q_j\in t^{j+1}S[t]\ (1\le j\le m),\qquad Q_m\ne0.
\]
The constant of $Q_0$ vanishes because $V_i$ vanishes through degree $k$. Add $Q_0w$ to row $i$ of $G^0$ to give row $i$ of $G$, and use the row's $Q_j$ as entry $i$ of $H_j$ for $1\le j\le m$. This proves all assertions.
\end{proof}

Use $\ell$ hub vertices and $m$ stages, and let $W_{\mathrm{stage}}(t)$ denote the resulting $(\ell+m)\times(\ell+m)$ polynomial delay matrix. A polynomial on an edge specifies the sum of its weighted delays. Between hubs use the matrix $G$. From hub $i$ to stage $j$ place the weight $(H_j)_i/t^j$. On stage $j$ place the self-loop $h_j$. For $2\le j\le m$, place an edge of weight $t$ from stage $j$ to stage $j-1$. From stage~$1$ to hub $k$ use $tw_k$. All these polynomials have zero constant. The last stage is accessible from every hub, and from that stage the descending chain reaches every hub. Each stage belongs to this strongly connected graph.

Replacing each monomial edge $ct^d$ of positive coefficient by a private path of $d$ edges with weights $c,1,\ldots,1$ produces a finite nonnegative matrix $A$ over $S$. Parallel edges of length one can be added in the adjacency matrix. For the determinant identity associated with this subdivision see McNew and Ormes \cite[Theorem~3.3]{MO15}. Section~\ref{sec:laurent} tracks the full polynomial presentation. The expanded graph is strongly connected. At the last stage there are cycles of two consecutive lengths. For each ordered pair of vertices, choose a walk from the first vertex through that stage to the second. Inserting copies of the two cycles gives walks of every sufficiently large length, since consecutive integers are coprime. Taking a common length for all pairs gives a strictly positive power of $A$.

For the order-$31$ and order-$33$ constructions in Section~\ref{sec:examples} we use fewer vertices by sharing the final part of each path. A related subdivision appears in Goel \cite[Proposition~2.6]{Goel26a}. For each destination $v$, let $D_v$ be the largest exponent of a monomial on an edge entering $v$. Form a chain of $D_v-1$ unit-weight edges ending at $v$. To realize a term $ct^d$ from $u$ to $v$, add an edge of weight $c$ from $u$ to the vertex at distance $d-1$ from $v$ on this chain. A term of degree $D_v$ uses the entire chain, so each new vertex lies on a path between original vertices. Strong connectivity and the two consecutive cycle lengths at the last stage persist. Hence the resulting matrix is primitive.

\section{Preserving the Laurent presentation}\label{sec:laurent}

\begin{proposition}\label{prop:graph-module}
Let $W_{\mathrm{stage}}(t)$ be the polynomial delay graph assembled in Section~\ref{sec:assembly} from the same-order data of Sections~\ref{sec:normalization}--\ref{sec:mixing} (retaining the defining identity \eqref{eq:graph-K} with $P_L=U_L(I-tB)V_L$), and let $A$ be the ordinary primitive matrix over $S$ obtained from $W_{\mathrm{stage}}(t)$ by either private-path subdivision or destination-suffix sharing. Then over $S[t,t^{-1}]$, the presentations $I-tA$ and $I-tB$ are unimodularly equivalent after adjoining identity blocks.
\end{proposition}

\begin{proof}
Write $X$ for the column of hub coordinates and $Z_j$ for the stage coordinates. The relation matrix before edge subdivision acts by the following components:
\begin{align*}
 &(I-G)X-\sum_{j=1}^m t^{-j}H_jZ_j,\\
 &d_1 Z_1-twX,\qquad d_j Z_j-tZ_{j-1}\quad(2\le j\le m).
\end{align*}
Working over $S[t,t^{-1}]$, set $Z_m=t^m W$. Starting from the last relation, eliminate $Z_{m-1},\ldots,Z_1$ by their unit pivots $-t$. This gives $Z_j=t^j(d_{j+1}\cdots d_m)W$, with empty product one, and the remaining stage relation is $t(DW-wX)$. Set $X=TY$ and divide that relation by $t$. Since $wT=e_1^{\mathsf T}$, the relation has a unit pivot in $Y_1$ and gives $Y_1=DW$. On the remaining column $(W,Y_2,\ldots,Y_\ell)^{\mathsf T}$ the hub matrix is
\begin{align*}
 &(I-G)T\operatorname{diag}(D,1,\ldots,1)
      -\sum_{j=1}^m H_j(d_{j+1}\cdots d_m)e_1^{\mathsf T}\\
 &\hspace{15mm}=(I-K)T\operatorname{diag}(D,1,\ldots,1)=TP_L,
\end{align*}
by \eqref{eq:graph-return} and \eqref{eq:graph-K}. Each canceled denominator divides the displayed first-column factor $D$, so this is an identity of polynomial matrices over $S$. Every substitution used a unimodular change of coordinates or elimination of a unit pivot. Since $T$ is unimodular and $P_L=U_L(I-tB)V_L$ is unimodularly equivalent over $S[t]$ to $I-tB$, this proves the assertion for the stage matrix. Subdivision of any edge adds only identity pivots: eliminating its private path coordinates in reverse order substitutes that original monomial in the hub or stage equation, and this argument also applies when the two endpoints coincide. The same elimination holds for destination-suffix sharing: eliminating each shared suffix chain in reverse order recovers $(I-W_{\mathrm{stage}}(t))\oplus I$ by elementary polynomial operations over $S[t]$.
\end{proof}

Boyle and Lind \cite[p.~50 and Theorem~8.8]{BL02} proposed approaching the Generalized Spectral Conjecture by strengthening a surjection of dimension modules to an isomorphism. Proposition~\ref{prop:graph-module} gives an isomorphism by reducing the presentations. We recall the direction of the dimension module criterion needed here \cite[Section~2]{BS16}. For the polynomial cokernel formulation see also \cite[arXiv version, Theorem~6.2]{BS19}. For a square matrix $C$ over $S$, put $\mathcal D_C=\varinjlim(S^k\xrightarrow{C}S^k\xrightarrow{C}\cdots)$. Write $[v,j]$ for a class at stage $j$. On $\mathcal D_C$ the operation $t[v,j]=[v,j+1]$ has inverse $[v,j]\mapsto[Cv,j]$. This identifies $\mathcal D_C$ with $\operatorname{coker}_{S[t,t^{-1}]}(I-tC)$: send $t^je_i$ to $[e_i,j]$ for $j\ge0$ and extend equivariantly. The inverse is induced by $[v,j]\mapsto t^jv$. The relation $I-tC$ gives precisely the defining compatibility of stages.

\begin{lemma}\label{lem:graph-SE}
An $S[t,t^{-1}]$-isomorphism $\mathcal D_A\cong\mathcal D_B$ gives a shift equivalence of $A$ and $B$ over $S$.
\end{lemma}

\begin{proof}
Lift the images of the finitely many stage-zero basis elements under the isomorphism and its inverse to common respective stages $a,b$. This defines matrices $J,H$ over $S$: the isomorphism sends $[v,0]$ to $[Jv,a]$ and its inverse sends $[u,0]$ to $[Hu,b]$. Commutation with $t^{-1}$ gives $[JAv,a]=[BJv,a]$. For all the basis vectors this equality is witnessed after finitely many transitions, so $B^k(JA-BJ)=0$ for one $k$. Replace $(J,a)$ by $(B^kJ,a+k)$, preserving the isomorphism and obtaining $JA=BJ$. Apply the same adjustment to $(H,b)$ to obtain $HB=AH$. The compositions induce the identity, so for one $s$,
\[
 A^s(HJ-A^{a+b})=0,\qquad B^s(JH-B^{a+b})=0,
\]
again by finitely many basis elements. Taking $s$ larger if necessary ensures $a+b+s>0$. With $J'=B^sJ$, the intertwining identities give $HJ'=A^{a+b+s}$ and $J'H=B^{a+b+s}$ as required.
\end{proof}

\subsection*{Strong shift equivalence directly over $S[t]$}

Write $\mathcal E_N(S[t])$ for the subgroup of $\mathrm{GL}_N(S[t])$ generated by the polynomial transvections $E_{ij}(f)=I+f(t)e_{ij}$ ($i\ne j$, $f\in S[t]$) and constant invertible matrices in $\mathrm{GL}_N(S)$, and call matrices in $\mathcal E_N(S[t])$ \emph{elementary}. By Proposition~\ref{prop:polynomial-normalization} and Lemma~\ref{lem:graph-mixing}, the multipliers $U_L,V_L,T$ lie in $\mathcal E_\ell(S[t])$.

We first refine Proposition~\ref{prop:graph-module} to an elementary equivalence over $S[t]$ without inverting~$t$. Eliminating the internal path coordinates of either private-path subdivision or destination-suffix sharing is unitriangular over $S[t]$ and therefore reduces $I-tA$ by polynomial shears to $(I-W_{\mathrm{stage}}(t))\oplus I_r$. In the stage relations of Proposition~\ref{prop:graph-module}, substitute $X=TY$ (via right multiplication by $T\oplus I_m$) and write $Z_0=Y_1$, so that $wX=Z_0$. Set $Q_j=\prod_{s=j}^m d_s$ ($1\le j\le m$), $Q_{m+1}=1$, and $W_m=Z_m$, and eliminate downwards from $j=m$ to $j=1$. At step~$j$ we have $Z_j=Q_{j+1}W_j$, and the stage-$j$ row on $(Z_{j-1},W_j)$ is $(-t,Q_j)$ with zeros elsewhere. Since $Q_j(0)=1$, put $q_j=(1-Q_j)/t\in S[t]$. Right multiplication on the columns $(Z_{j-1},W_j)$ by the product of two elementary shears
\[
 \begin{pmatrix}Q_j&-q_j\\ t&1\end{pmatrix}
 =\begin{pmatrix}1&-q_j\\ 0&1\end{pmatrix}
  \begin{pmatrix}1&0\\ t&1\end{pmatrix}
\]
changes row~$j$ to $(0,1)$, and clearing the pivot column by elementary row shears splits off a summand $I_1$ while substituting $(Z_{j-1},W_j)=(Q_j W_{j-1},t W_{j-1})$ in all remaining rows (so row~$j-1$ receives coefficient $d_{j-1}Q_j=Q_{j-1}$ on $W_{j-1}$ for $j\ge2$). After step~$1$ (which handles $m=1$ and $\ell=1$ identically), we have $Y_1=DW_0$ and $Z_j=t^j Q_{j+1}W_0$ ($1\le j\le m$), so by the computation in Proposition~\ref{prop:graph-module} the hub matrix on $(W_0,Y_2,\ldots,Y_\ell)^{\mathsf T}$ is exactly $TP_L$, yielding $(TP_L)\oplus I_{r+m}$. Multiplying on the left by $(U_L^{-1}T^{-1})\oplus I_{r+m}$ and on the right by $V_L^{-1}\oplus I_{r+m}$ gives an elementary polynomial equivalence
\begin{equation}\label{eq:elem-poly-equiv}
 U\bigl((I-tA)\oplus I_{k_A}\bigr)V=(I-tB)\oplus I_{k_B}
\end{equation}
over $S[t]$ with $U,V\in\mathcal E_N(S[t])$ ($k_A=0$, $k_B=r+m$).

The next proposition gives the implication from stable elementary equivalence to strong shift equivalence in the correspondence of Boyle and Schmieding \cite[arXiv version, Theorem~7.2]{BS19}. We give a block companion proof with the constant changes of basis allowed in $\mathcal E_N(S[t])$.

\begin{proposition}\label{prop:elem-poly-sse}
Let $S$ be any commutative unital ring, and let $A\in M_{n_A}(S)$, $B\in M_{n_B}(S)$. If there exist $k_A,k_B\ge0$ with $N=n_A+k_A=n_B+k_B$ and elementary polynomial matrices $U,V\in\mathrm{GL}_N(S[t])$ satisfying \eqref{eq:elem-poly-equiv}, then $A$ and $B$ are strongly shift equivalent over~$S$.
\end{proposition}

\begin{proof}
Note first that zero-padding $C\mapsto C\oplus 0$ is an elementary strong shift equivalence, since $C\oplus 0=\binom{I}{0}(C,0)$ and $(C,0)\binom{I}{0}=C$; similarly, constant conjugation $C\mapsto QCQ^{-1}$ ($Q\in\mathrm{GL}_n(S)$) is an elementary strong shift equivalence via $C=Q^{-1}(QC)$ and $(QC)Q^{-1}=QCQ^{-1}$.

\emph{Step 1 (Constant normalization).} Evaluating \eqref{eq:elem-poly-equiv} at $t=0$ gives $U(0)V(0)=I_N$. Put $A_1=U(0)(A\oplus 0_{k_A})U(0)^{-1}$, $B_1=B\oplus 0_{k_B}$, $\widetilde U=UU(0)^{-1}$, and $\widetilde V=V(0)^{-1}V$. Then $A_1$ is strongly shift equivalent to $A$, $B_1$ is strongly shift equivalent to $B$, both $\widetilde U$ and $\widetilde V$ are elementary with $\widetilde U(0)=\widetilde V(0)=I_N$, and $\widetilde U(I-tA_1)\widetilde V=I-tB_1$.

\emph{Step 2 (Separating the constant factor).} Pad by one extra coordinate to size $N'=N+1$, setting $A_2=A_1\oplus 0$ and $B_2=B_1\oplus 0$. We claim that for every elementary $W\in\mathrm{GL}_N(S[t])$, the padded matrix $W\oplus 1$ factors as a product of matrices $I+tuv^{\mathsf T}$ (with $u,v\in S^{N'}$ satisfying $v^{\mathsf T}u=0$) followed by $W(0)\oplus 1$. Constant conjugations preserve this form because $Q(I+tuv^{\mathsf T})Q^{-1}=I+t(Qu)(v^{\mathsf T}Q^{-1})$ with $(v^{\mathsf T}Q^{-1})(Qu)=v^{\mathsf T}u=0$. For a transvection $E_{ab}(f)$ ($a\ne b$ in $\{1,\ldots,N\}$), write $f(t)=f(0)+\sum_{k\ge1}c_k t^k$, so $E_{ab}(f)=\bigl(\prod_{k\ge1}E_{ab}(c_k t^k)\bigr)E_{ab}(f(0))$. If $N\le1$, only constant factors arise. For $N\ge2$ we prove the factorization of $E_{ab}(ct^{k+1})$ by induction on $k\ge0$, simultaneously for all distinct $a,b$ in the enlarged index set $\{1,\ldots,N'\}$. The base case is $E_{ab}(ct)=I+t(ce_a)e_b^{\mathsf T}$. At each induction step choose any $r\in\{1,\ldots,N'\}\setminus\{a,b\}$ and use
\[
 E_{ab}(ct^{k+2})=E_{ar}(ct^{k+1})E_{rb}(t)E_{ar}(-ct^{k+1})E_{rb}(-t).
\]
Applying the claim to $\widetilde U$ and $\widetilde V$ (whose evaluations at $t=0$ are $I_N$) expresses $\widetilde U\oplus 1$ and $\widetilde V\oplus 1$ as finite products of matrices of the form $I+tuv^{\mathsf T}$ ($v^{\mathsf T}u=0$).

\emph{Step 3 (Block companions and right multiplication).} In Steps~3 and~4, block indices start at zero and unspecified blocks are zero. For a tuple $M=(M_0,\ldots,M_{d-1})$ ($d\ge1$) of $N'\times N'$ matrices over $S$, set $P(M)=I-\sum_{k=0}^{d-1}t^{k+1}M_k$ and define the $dN'\times dN'$ block companion matrix $C_d(M)$ whose first block row is $(M_0,M_1,\ldots,M_{d-1})$, whose first block subdiagonal is $I_{N'}$, and whose other blocks are zero. Clearly $C_1(A_2)=A_2$, and appending a zero block $M\mapsto(M,0)$ preserves strong shift equivalence in one elementary step: writing $C_{d+1}(M,0)=\left(\begin{smallmatrix}C_d(M)&0\\ E&0\end{smallmatrix}\right)=\binom{C_d(M)}{E}(I,0)$, reversing the product yields $(I,0)\binom{C_d(M)}{E}=C_d(M)$.

Now let $X_0=uv^{\mathsf T}$ with $v^{\mathsf T}u=0$ (so $X_0^2=0$). Then $P(M)(I+tX_0)=P(M')$ where $M'_0=M_0-X_0$, $M'_j=M_j+M_{j-1}X_0$ ($1\le j<d$), and $M'_d=M_{d-1}X_0$. Let $P_{\mathrm{blk}}\in\mathrm{GL}_{(d+1)N'}(S)$ be the block matrix with $I_{N'}$ on the diagonal and $X_0$ on the first superdiagonal; since $X_0^2=0$, its inverse $Q_{\mathrm{blk}}$ has $I_{N'}$ on the diagonal and $-X_0$ on the first superdiagonal. Direct block multiplication gives
\[
 P_{\mathrm{blk}}C_{d+1}(M')Q_{\mathrm{blk}}
 =\begin{pmatrix}C_d(M)&0\\ E&-uv^{\mathsf T}\end{pmatrix},
 \qquad E=(0,\ldots,0,I_{N'}).
\]
Any block-lower-triangular matrix of this shape with $v^{\mathsf T}u=0$ is strongly shift equivalent to $C_d(M)$: an elementary step via
\begin{align*}
 \begin{pmatrix}C_d(M)&0\\ E&-uv^{\mathsf T}\end{pmatrix}
 &=\begin{pmatrix}I&0&0\\ 0&I&-u\end{pmatrix}
   \begin{pmatrix}C_d(M)&0\\ E&0\\ 0&v^{\mathsf T}\end{pmatrix}\\
 &\longleftrightarrow
  \begin{pmatrix}C_d(M)&0\\ E&0\\ 0&v^{\mathsf T}\end{pmatrix}
  \begin{pmatrix}I&0&0\\ 0&I&-u\end{pmatrix}
 =\begin{pmatrix}C_d(M)&0&0\\ E&0&0\\ 0&v^{\mathsf T}&0\end{pmatrix}
\end{align*}
(using $-v^{\mathsf T}u=0$) produces a zero last column, and two elementary steps (deleting the last column and corresponding row, then the last block of $N^{\prime}$ columns and corresponding rows) reduce it first to $\left(\begin{smallmatrix}C_d(M)&0\\ E&0\end{smallmatrix}\right)$ and then to $C_d(M)$. Hence $C_{d+1}(M')$ is strongly shift equivalent to $C_d(M)$.

\emph{Step 4 (Transpose duality and left multiplication).} For $0\le r\le d-1$, define the $dN'\times dN'$ hybrid companion matrix $H_r(M)$ whose block row~$a$ has: $M_a$ in column~$0$ and $I_{N'}$ in column~$a+1$ (for $a<r$); $M_r$ in column~$0$ and $M_b$ in column~$b$ for every $b>r$ (for $a=r$); $I_{N'}$ in column~$0$ (for $a=r+1$); and $I_{N'}$ in column~$a-1$ (for $a>r+1$). Then $H_0(M)=C_d(M)$ and $H_{d-1}(M)=C_d(M^{\mathsf T})^{\mathsf T}$, where $M^{\mathsf T}=(M_0^{\mathsf T},\ldots,M_{d-1}^{\mathsf T})$. For each $1\le r\le d-1$, define $L_r,R_r\in M_{dN'}(S)$ by letting $L_r$ have $I_{N'}$ on the diagonal for $a<r$, block row~$r$ equal to $(0,\ldots,0,M_r,M_{r+1},\ldots,M_{d-1})$, and $I_{N'}$ at $(a,a-1)$ for $a>r$; and letting $R_r$ have $M_a$ in column~$0$ and $I_{N'}$ in column~$a+1$ for $a<r$, $I_{N'}$ at $(r,0)$, and $I_{N'}$ on the diagonal for $a>r$. Direct block multiplication checks $L_rR_r=H_r(M)$ and $R_rL_r=H_{r-1}(M)$, so $C_d(M)$ is strongly shift equivalent to $C_d(M^{\mathsf T})^{\mathsf T}$. Because transposition preserves strong shift equivalence and $((I+tX_0)P(M))^{\mathsf T}=P(M^{\mathsf T})(I+tX_0^{\mathsf T})$, Step~3 implies that left multiplication by $I+tuv^{\mathsf T}$ ($v^{\mathsf T}u=0$) also preserves strong shift equivalence of block companions.

\emph{Step 5 (Conclusion).} Applying Steps~3 and~4 successively to the factors of $\widetilde U\oplus 1$ on the left and $\widetilde V\oplus 1$ on the right converts $P(A_2)=I-tA_2$ into a tuple $M^*$ with $P(M^*)=(\widetilde U\oplus 1)(I-tA_2)(\widetilde V\oplus 1)=I-tB_2=P(B_2)$ while keeping $C_d(M^*)$ strongly shift equivalent to $C_1(A_2)=A_2$. Comparing coefficients of $t^{k+1}$ gives $M^*=(B_2,0,\ldots,0)$, so deleting the trailing zero blocks yields strong shift equivalence between $C_d(M^*)$ and $C_1(B_2)=B_2$. By transitivity, $A$ and $B$ are strongly shift equivalent over~$S$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
As observed in Section~\ref{sec:normalization}, every unital subring of $\R$ other than $\Z$ is dense.

When $S$ is dense, or when $S=\Z$ and $\rho>1$, Sections~\ref{sec:scalar}--\ref{sec:assembly} construct a primitive matrix $A$ over $S$, and the elementary $S[t]$-reduction \eqref{eq:elem-poly-equiv} together with Proposition~\ref{prop:elem-poly-sse} yields strong shift equivalence (and hence shift equivalence, also obtained directly from Proposition~\ref{prop:graph-module} and Lemma~\ref{lem:graph-SE}) between $A$ and $B$ over~$S$.

It remains to treat $S=\Z$ with $\rho\le1$. The product of the moduli of the nonzero eigenvalues $\lambda_1,\ldots,\lambda_k$ of $B\in M_\ell(\Z)$ is the absolute value of the leading coefficient of $p(t)=\det(I-tB)$, a positive integer; hence $\prod_{i=1}^k|\lambda_i|\ge1$. Since $\rho=\lambda_1$ strictly dominates $|\lambda_i|$ for $i\ge2$, the case $\rho<1$ is impossible, and $\rho=1$ forces $k=1$, so $\det(zI-B)=z^{\ell-1}(z-1)$. By Cayley--Hamilton, $B^{\ell-1}(B-I)=0$, so $B^{\ell}=B^{\ell-1}$ is a rank-one integral idempotent. Put $M_j=B^j\Z^\ell$ ($0\le j\le\ell-1$), each a finitely generated free abelian group. For $0\le j<\ell-1$, let $i_j\colon M_{j+1}\to M_j$ be the inclusion and $q_j\colon M_j\to M_{j+1}$ the map induced by $B$. Then $B|_{M_j}=i_jq_j$ and $B|_{M_{j+1}}=q_ji_j$. Choosing $\Z$-bases yields a chain of $\ell-1$ elementary strong shift equivalences from $B$ to the identity $(1)$ on $M_{\ell-1}\cong\Z$, giving both conclusions at the boundary.
\end{proof}

\section{A direct proof for two-dimensional integral matrices}\label{sec:quadratic-direct}

We consider Problem~4.11.6 of the arXiv version of \cite{BS24}, solved for shift equivalence by Liu \cite{Liu26}. For the negative determinant case, Liu uses a $2\times2$ polynomial matrix with a recurrence governing the truncation \cite[Theorem~3]{Liu26}. We give a direct construction with at most one auxiliary vertex before subdivision. It uses the polynomial reduction of Section~\ref{sec:laurent} and yields the order bound of Proposition~\ref{prop:quadratic-size}.

\begin{proposition}\label{prop:quadratic-direct}
Every $2\times2$ integral matrix $A$ with an irrational simple positive eigenvalue $\rho$ strictly dominating its other eigenvalue is strongly shift equivalent, and hence shift equivalent, over $\Z$ to a primitive integral matrix.
\end{proposition}

\begin{proof}
Write $\lambda$ for the other eigenvalue, which is irrational and real. The trace $a=\rho+\lambda$ is a positive integer. The Perron line has irrational slope, since a rational eigenline of an integral matrix gives a rational eigenvalue. Choose a right eigenvector $v$ with first coordinate positive and a left eigenfunctional $\varphi$ satisfying $\varphi(v)=1$. Two successive sufficiently late continued-fraction convergents to the slope give primitive lattice vectors $u_1,u_2$ of determinant $\pm1$, with their first coordinates positive, whose rays bracket the ray of $v$. Their directions tend to the direction of $v$, so $\varphi(u_i)>0$ for both $i$. In this basis $v$ has strictly positive coordinates. It follows that the Perron projection $P=v\varphi$ has strictly positive entries and trace one. With $C=(u_1\ u_2)\in\mathrm{GL}_2(\Z)$, the conjugate $B=C^{-1}AC$ satisfies $I-tB=C^{-1}(I-tA)C$ and takes the form
\[
 B=\lambda I+(\rho-\lambda)P.
\] If $\lambda>0$, this integral matrix is strictly positive. More generally, its off-diagonal entries are strictly positive for either sign of $\lambda$. If both diagonal entries are nonnegative, its positive trace ensures a loop, so $B$ is primitive. Thus it remains only to treat, after interchanging the two basis vectors, an integral matrix of the form
\[
 B=\begin{pmatrix}a+e&m\\ n&-e\end{pmatrix},\qquad a,e,m,n\ge1.
\]
Put $b=-\det B=e(a+e)+mn$. In particular $b-1\ge e(a+e)$. Set $p=1-at-bt^2$ and
\[
 h=at+(b-1)t^2,\qquad D=1-h,\qquad
 U=1-p/D=t^2/D,\qquad
 \mu=\frac{a+\sqrt{a^2+4(b-1)}}{2}.
\]
Since $(a+e)((a+e)-a)=e(a+e)\le b-1$, the positive root $\mu$ of $x(x-a)=b-1$ satisfies $\mu\ge a+e\ge2$ and $\mu>e$. Put $\delta=1/\mu$. This is the unique smallest-modulus zero of $D$ and is simple, since $a>0$. The series $U$ has nonnegative coefficients and $[t^n]U\,\delta^n$ tends to a strictly positive constant. These facts follow from the geometric series in $h$ and partial fractions, or directly from the characteristic roots of the order-two recurrence.

Choose $r>\delta$ with $re<1$. The trailing entry $u=1+et$ of $I-tB$ and its inverse have integer Taylor coefficients and are holomorphic on $|t|\le r$. Elementary row and column additions using $u^{-1}$ diagonalize the pencil to $\operatorname{diag}(p/u,u)$. Multiplication by $\operatorname{diag}(u,u^{-1})$, which is a finite product of elementary shears, yields $H=\operatorname{diag}(p,1)$. In every shear truncate its parameter after degree $L$. The resulting $P_L$ is polynomial-unimodularly equivalent over $\Z[t]$ to $I-tB$, agrees with $H$ through degree $L$, and $\|P_L-H\|_\delta\to0$, where $\|F\|_\delta=\sum_{i,j,n}|[t^n]F_{ij}|\delta^n$. Indeed each Taylor truncation converges in this norm by Cauchy's estimate, and multiplication is continuous.

Put
\[
 T=\begin{pmatrix}1-t&-1\\t&1\end{pmatrix},\quad
 v=\binom{1-t}{t},\quad w=(1,1).
\]
Here $\det T=1$, its first column is $v$, and the first row of $T^{-1}$ is $w$. Both components of $vU$ are coefficientwise nonnegative. Indeed, the first component is
\[
 (1-t)U=t^2+\frac{(a-1)t^3+(b-1)t^4}{D};
\]
the second is $t^3/D$. Their coefficients of $(1-t/\delta)^{-1}$ in the partial fraction expansion are strictly positive, using $b-1\ge e(a+e)>0$. Their degree-$n$ coefficients are therefore bounded below by a positive multiple of $\mu^n$ for all sufficiently large $n$.

Consider the rational matrix
\[
 K=I-T P_L\operatorname{diag}(D^{-1},1)T^{-1}.
\]
Replacing $P_L$ by $H$ gives $vUw$. Since $[t^n]D^{-1}$ is bounded by a constant times $\mu^n$, convolution bounds each degree-$n$ coefficient of the error by $C'\mu^n\|P_L-H\|_\delta$, with $C'$ independent of $L$. The error vanishes through degree $L$. For $L$ large enough, $K(0)=0$ and every entry has nonnegative integer coefficients, strictly positive for every sufficiently large degree. The two entries in any one row differ by a polynomial, as the part with denominator $D$ is a column times $w$.

Choose $k\ge2$ beyond the degrees of these differences and of the polynomials $DK_{i1}$. In row $i$ let $Z_i$ consist of the terms of $K_{i1}$ of degree greater than $k$, and put $C_{ij}=K_{ij}-Z_i$. These $C_{ij}$ are precisely the nonnegative polynomial heads through degree $k$. The polynomial $q_i=DZ_i$ has nonnegative coefficients: it vanishes through degree $k$, and in higher degrees its coefficients are those of $hC_{i1}$, from $DZ_i=DK_{i1}-C_{i1}+hC_{i1}$. Also $q_i$ is nonzero, as $Z_i$ is nonzero. Thus $q_i/t\in t\Z_+[t]$.

Build a polynomial graph with two hubs and one auxiliary vertex. Put $C_{ij}$ on the hub edges, $q_i/t$ on the edge from hub $i$ to the auxiliary vertex, $t$ on the edge from the auxiliary vertex to each hub, and $h$ on the auxiliary loop. Split monomials into paths with one integral multiplicity and all remaining multiplicities one. The graph is strongly connected, since both $q_i$ are nonzero. The term $at$ in $h$ gives a loop of length one. Its ordinary integral adjacency matrix is therefore primitive.

It remains to check the integral shift-equivalence class. Put $q=(q_1,q_2)^{\mathsf T}$ and $C=(C_{ij})$, so $K=C+q w/D$. Over $\Z[t,t^{-1}]$ the matrix before path subdivision has relations
\[
 (I-C)X-(q/t)Z=0,\qquad DZ-twX=0.
\]
In the coordinates $X=TY$ and $Z=tW$, the second relation eliminates $Y_1=DW$ by a unit pivot. On $(W,Y_2)$ the hub relations have coefficient matrix
\[
 (I-C)T\operatorname{diag}(D,1)-q e_1^{\mathsf T}
 =(I-K)T\operatorname{diag}(D,1)=T P_L.
\]
Here $wT=e_1^{\mathsf T}$. Subdivision adds only identity pivots, by eliminating the variables on each path. Consequently the Laurent cokernel of the ordinary primitive pencil is isomorphic to that of $I-tA$. Lemma~\ref{lem:graph-SE} therefore gives shift equivalence. For the stronger assertion, use the polynomial elimination in Section~\ref{sec:laurent} with a single auxiliary stage. In the coordinates $X=TY$ the stage row on $(Y_1,Z)$ is $(-t,D)$. The two shears there reduce this row to $(0,1)$ and substitute $(Y_1,Z)=(DW,tW)$ without inverting $t$. The same hub block $TP_L$ results. Since $T=E_{12}(-1)E_{21}(t)$ and the truncations defining $P_L$ preserve the shear factorizations, Proposition~\ref{prop:elem-poly-sse} gives strong shift equivalence to $B$, hence to $A$ by integral similarity.
\end{proof}

\begin{proposition}[A size bound in the quadratic case]\label{prop:quadratic-size}
In Proposition~\ref{prop:quadratic-direct} put $b=|\det A|$ and $a=\operatorname{tr}A$. For positive determinant there is a realization of size two. For negative determinant one can take a primitive representative of size at most $9L+27$, where
\[
 L=4+\left\lceil (1+\sqrt b/a)\log(2^{18}b^{12})\right\rceil.
\]
In particular a uniform size bound is $O(\sqrt b\log(2b))$.
\end{proposition}

\begin{proof}
It suffices to consider the nontrivial case of the previous proof. Here $a,e,m,n\ge1$, $b=e(a+e)+mn\ge3$ and $a+e\le\mu\le b$. The upper bound follows by evaluating $x(x-a)$ at $x=b$, using $a\le b-2$. Put $\kappa=e/\mu$. Since $\mu\le a+\sqrt b$ and $\mu-e\ge a$,
\[
 0<\kappa<1,\qquad (1-\kappa)^{-1}\le\mu/a\le1+\sqrt b/a.
\]
Write $g_j=[t^j]D^{-1}$ and $s=\mu-a$. The recurrence with positive coefficients gives $g_j\le\mu^j$ by induction. Its exact solution gives the complementary bound
\[
 g_j=\frac{\mu^{j+1}-(-s)^{j+1}}{\mu+s}
 \ge\frac{a}{\mu+s}\,\mu^j
 \ge\frac{\mu^j}{2\mu}
 \qquad (j\ge0).
\]
Here $s/\mu<1$, so $1-(-s/\mu)^{j+1}\ge1-s/\mu$. The two components of $vU$ in the preceding proof therefore have degree-$j$ coefficients at least $\mu^j/(2b^5)$ for all $j\ge4$: use $(b-1)t^4/D$ in the first and $t^3/D$ in the second.

For clarity, a product yielding $H=\operatorname{diag}(p,1)$ before Taylor truncation is
\[
 E_{12}(u)E_{21}(-u^{-1})E_{12}(u)W
 E_{12}(mt/u)(I-tB)E_{21}(nt/u),\qquad
 W=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad u=1+et.
\]
The first four factors are $\operatorname{diag}(u,u^{-1})$. Only three parameters have infinite Taylor series, namely $-u^{-1}$, $mt/u$ and $nt/u$. Truncating each after degree $L$ gives a truncation error of norm at most $b\kappa^L$. For the first the tail norm is $\kappa^{L+1}/(1-\kappa)$, and for $mt/u$ it is $m\kappa^L/(\mu-e)$, with the same formula for $n$. All seven factors, before and after truncation, have matrix norm at most $3b$. Indeed $\|u\|_\delta\le2$, $\|u^{-1}\|_\delta\le\mu\le b$, $m,n\le b$, and
\[
 \|I-tB\|_\delta=2+(a+2e+m+n)/\mu\le b+4.
\]
The telescoping identity for the product yields $\|P_L-H\|_\delta\le3b(3b)^6\kappa^L$. Put $E=P_L-H$. Since $g_j\le\mu^j$, each degree-$j$ coefficient of $TE\operatorname{diag}(D^{-1},1)$ multiplied by $\delta^j$ is bounded in absolute value by $\|T\|_\delta\|E\|_\delta$. Right multiplication by $T^{-1}$ costs at most a further factor $\|T^{-1}\|_\delta$. Both outer norms equal $3+2\delta\le4$. Thus for every entry of $K-vUw$,
\[
 \mu^{-j}\big|[t^j](K-vUw)_{ik}\big|\le16\cdot 3^7 b^7\kappa^L.
\]
Our choice of $L$ ensures $\kappa^L\le\exp(-L/(1+\sqrt b/a))<(2^{18}b^{12})^{-1}$. Since $16\cdot3^7/2^{18}<1/4$, the error is strictly smaller than $\mu^j/(4b^5)$. The initial jets agree, so this $L$ gives all the coefficient inequalities needed in Proposition~\ref{prop:quadratic-direct}.

The seven-factor display gives $\deg P_L\le3L+3$, whence $\deg(DK)\le3L+7$ by $DK=DI-TP_L\operatorname{diag}(1,D)T^{-1}$. The polynomial differences of entries in a row of $K$ also have degree at most $3L+7$. Choose the head cutoff $k=3L+8$. All edge polynomials in the three-vertex graph then have degree at most $k+1=3L+9$: the hub heads have degree at most $k$, the auxiliary loop $h$ has degree $2$, the exit edges $t$ have degree $1$, and $q_i=DK_{i1}-DC_{i1}$ has degree at most $k+2$ (so $q_i/t$ has degree at most $k+1$).

To avoid unnecessary vertices in subdivision, let $d_j$ be the maximum incoming degree at a vertex $j$. Attach to $j$ one directed chain of length $d_j-1$ terminating at $j$, with unit weights. For each term $ct^u$ from $i$ to $j$, put an edge of multiplicity $c$ from $i$ to the vertex on that chain at distance $u-1$ from $j$. Every new vertex is reachable and can reach its terminal vertex. Eliminating the chain variables by unit pivots recovers all original polynomial edges simultaneously. Counting each original vertex $j$ together with its $d_j-1$ chain vertices uses $\sum_{j=1}^3 d_j\le3(k+1)=9L+27$ vertices in total, giving the stated bound.
\end{proof}

\section{Exact examples and realization certificates}\label{sec:examples}

\begin{proposition}\label{prop:family}
For each integer $q\ge0$ set $h=9q+5$ and define
\[
 F=\begin{pmatrix}1&0&2\\0&1&-1\end{pmatrix},\qquad
 G_h=\begin{pmatrix}1&1\\2&0\\ h&2h\end{pmatrix},\qquad B_h=FG_h.
\]
The minimum order of a nonnegative integral representative of the shift equivalence class of $B_h$ is three, attained by the primitive $G_hF$. Its nonzero spectrum is irrational quadratic and can be realized by a primitive matrix of order two.
\end{proposition}

\begin{proof}
Direct multiplication gives
\[
 B_h=\begin{pmatrix}1+2h&1+4h\\2-h&-2h\end{pmatrix},\qquad
 A_h=G_hF=\begin{pmatrix}1&1&1\\2&0&4\\ h&2h&0\end{pmatrix}.
\]
Every entry of $A_h^2$ is positive, and the two matrices are elementarily strongly shift equivalent. The characteristic polynomial of $B_h$ is $z^2-z-(9h+2)$; its discriminant is $9(1+4h)$ with $1+4h=3(12q+7)$ having odd $3$-adic valuation. The ordinary primitive companion is $\left(\begin{smallmatrix}1&9h+2\\1&0\end{smallmatrix}\right)$. If an integral $2\times2$ matrix $C$ is shift equivalent to $B_h$, its nonzero spectrum gives $\operatorname{tr}C=1$. Reduce the intertwining identities modulo~$3$. Since $B_h\equiv 2I$ is invertible, the product of the square connecting matrices giving $B_h^d$ is invertible. Each connecting matrix is therefore invertible over $\F_3$, and $C\equiv 2I$. A nonnegative such $C$ has trace at least four. Order one is impossible since both eigenvalues are nonzero. This proves the minimum. In fact the same order bounds hold for every positive $h\equiv2\pmod3$. The progression in the statement enforces the irrationality.
\end{proof}

\begin{proposition}\label{prop:rank-two-trace}
Let $B$ be a primitive nonnegative integer matrix of ordinary rank two. If $d$ diagonal entries are positive, then $B$ is elementarily strongly shift equivalent over the nonnegative integers to a primitive matrix of order at most $d+2\le\operatorname{tr}B+2$. In particular the bound is three when the trace is one.
\end{proposition}

\begin{proof}
Let $C$ be the cone generated by the columns of $B$ in their real span $H$. It is a full-dimensional, finitely generated pointed cone in the plane $H$: indeed $C$ lies in the nonnegative orthant. It therefore has two boundary rays. All rows and columns of $B$ are nonzero by primitivity. For every $j$ with $B_{jj}=0$, the coordinate functional $x\mapsto x_j$ is nonnegative on $C$ and nonzero on $H$, since row $j$ is nonzero. It vanishes on column $j$, which must therefore belong to one of the two boundary rays.

Keep the $d$ positive diagonal indices as singleton groups, and group the remaining columns by boundary ray, omitting empty groups. For each group $g$ let $x_g$ be the primitive nonnegative integral generator of its ray. Each column with index $j$ in $g$ is $k_jx_g$ for a positive integer $k_j$; this follows by dividing any nonzero integral vector on the ray by its coordinate gcd. Form $X$ with columns $x_g$, and set $Y_{gj}=k_j$ for $j\in g$ and $Y_{gj}=0$ otherwise. Then $B=XY$, so $YX$ gives the asserted elementary strong shift equivalence. It is primitive because if $B^m$ is positive then $(YX)^{m+1}=YB^mX$ is positive: every row of $Y$ and every column of $X$ is nonzero. There are at most $d+2$ groups.
\end{proof}

\paragraph{The matrix singled out in 1993.}
Boyle and Handelman \cite[p.~147]{BH93} singled out $B_0=\left(\begin{smallmatrix}2&3\\3&-1\end{smallmatrix}\right)$ and reported that orders two and three could be excluded for primitive integral representatives of its shift equivalence class. Liu \cite[Example~7]{Liu26} exhibits an order-four primitive representative and a lag-two certificate for the matrix obtained from $B_0$ by interchanging the two coordinates. We give a different certificate and then extend the sharp order bound to an infinite family.
\[
 A_0=\begin{pmatrix}1&0&1&1\\0&0&1&3\\1&2&0&2\\2&2&0&0\end{pmatrix},\quad
 X=\begin{pmatrix}1&0\\2&-1\\1&1\\0&2\end{pmatrix},\quad
 Y=\begin{pmatrix}4&4&1&3\\1&0&2&4\end{pmatrix}.
\]
The minimum entry of $A_0^3$ is two. Direct multiplication gives $A_0X=XB_0$, $YA_0=B_0Y$, $XY=A_0^2$, and $YX=B_0^2$. The lower bound is reproved below as part of an infinite family. The pencil construction below also yields a uniform $31$-state representative for $B_0=B_{3,3}$.

\subsection{An infinite family of minimum order four}\label{sec:minimum-four}

\begin{proposition}\label{prop:minimum-four}
For every integer $h\ge1$ put $m=4h-1$ and
\[
 B=\begin{pmatrix}2h&m\\m&1-2h\end{pmatrix},\qquad
 k=\frac{5m^2-1}{4}.
\]
The minimum order of a nonnegative integral matrix shift equivalent over $\Z$ to $B$ is four, attained by a primitive matrix. The same minimum holds for strong shift equivalence over $\Z$. The nonzero spectrum alone is realized by the primitive order-two companion of $z^2-z-k$.
\end{proposition}

\begin{proof}
Set $d=5h-1$ and $b=(2h-1)d-1=h(10h-7)$. Define
\[
 A=\begin{pmatrix}1&0&1&1\\0&0&1&5h\\b-h&b&0&hd\\1&1&0&0\end{pmatrix},\qquad
 X=\begin{pmatrix}h&2h-1\\h&2h\\b&h\\1&0\end{pmatrix},\qquad
 Y=\begin{pmatrix}1&0&2&5h+1\\5h-2&d&-1&-1\end{pmatrix}.
\]
Here $b-h=2h(5h-4)>0$. The graph of $A$ is strongly connected and vertex one has a self-loop. Thus $A$ is primitive. Direct multiplication gives the lag-two identities
\[
 AX=XB,\qquad YA=BY,\qquad XY=A^2,\qquad YX=B^2.
\]
The characteristic polynomial of $B$ is $z^2-z-k$ with discriminant $5m^2$.

Suppose a nonnegative integral representative had order at most three. Append zeros to obtain an order-three representative $C$. Rational shift equivalence preserves the nonzero spectrum including multiplicities, so the characteristic polynomial is $z(z^2-z-k)$. Its trace is one, and after a simultaneous permutation its diagonal is $(1,0,0)$. Work briefly modulo $m$. Write $s=2h$, so $B\equiv sI$ and $k=md-h$ is a unit modulo $m$. Cayley--Hamilton gives $kC=C^2(C-I)$, hence $\operatorname{im} C=\operatorname{im}C^e$ for every $e\ge1$. For any lag-$e$ shift equivalence write $C^e=JK$, where $CJ=JB$. Thus $(C-sI)C^e=0$ and consequently $C^2=sC$ modulo $m$. This argument also applies for composite $m$.

Put $u=C_{12}C_{21}$, $v=C_{13}C_{31}$ and $r=C_{23}C_{32}$. Reading the three diagonal entries of $C^2=sC$ gives
\[
 u+r\equiv v+r\equiv0,\qquad 1+u+v\equiv s\pmod m.
\]
As $4h\equiv1\pmod m$ and $m$ is odd, this implies $u\equiv v\equiv-h\pmod m$ and $r\equiv h\pmod m$. In particular $u,v\ge3h-1=(3m-1)/4$ and $r>0$. The linear coefficient of the characteristic polynomial yields $k=u+v+r$. Expanding $\det C=0$ gives $r=L_1+L_2$, where $L_1=C_{12}C_{23}C_{31}$ and $L_2=C_{13}C_{32}C_{21}$. Their product is $uvr$, so $r^2\ge4uvr$, whence $r\ge4uv$ since $r>0$. Therefore
\[
 k\ge u+v+4uv\ge\frac{9m^2-1}{4}>\frac{5m^2-1}{4}=k,
\]
a contradiction. For the strong equivalence, set $L_0=\Z^4$, $L_1=X\Z^2+A\Z^4$, and $L_2=X\Z^2$. The identities $AX=XB$ and $A^2=XY$ give $AL_i\subseteq L_{i+1}\subseteq L_i$ for $i=0,1$. In integral bases, inclusion and $A$ give elementary strong shift equivalences between consecutive restrictions. Since $YX=B^2$ is nonsingular, the columns of $X$ form a basis of $L_2$ in which the last restriction is $B$.
\end{proof}

\paragraph{A uniform quadratic family.}
For all integers $u,v\ge3$, the matrix $B_{u,v}=\left(\begin{smallmatrix}2&u\\v&-1\end{smallmatrix}\right)$ has a primitive integral representative of order $31$ in its strong shift equivalence (and hence shift equivalence) class. The order $31$ comes from applying a single graph construction to the entire family. For example, $B_{3,3}=B_0$ already has a representative of order four. For an explicit certificate put $X=u-3$, $Y=v-3$, $D=1-t-6t^2$, $x=1+t$, $k=1-t+t^2$ and
\[
 C=\begin{pmatrix}x(2-xk)&xk-1\\1-xk&k\end{pmatrix},\quad
 T=\begin{pmatrix}1-t&-1\\t&1\end{pmatrix},\quad
 P=C\begin{pmatrix}1&utk\\0&1\end{pmatrix}(I-t B_{u,v})
     \begin{pmatrix}1&0\\vtk&1\end{pmatrix}.
\]
The displayed coordinate changes have determinant one; explicitly,
\[
 C=\begin{pmatrix}1&x\\ 0&1\end{pmatrix}
   \begin{pmatrix}1&0\\ -k&1\end{pmatrix}
   \begin{pmatrix}1&x\\ 0&1\end{pmatrix}
   \begin{pmatrix}0&-1\\ 1&0\end{pmatrix}
\]
is a product of elementary polynomial shears and a constant matrix (and the same factorization applies to $C_2,C_3$ in the forward construction below). Form $N=DI-TP\operatorname{diag}(1,D)T^{-1}$ and truncate the first and second rows of $N/D$ at degrees $10$ and $9$ to obtain the matrix $G$. Set $q_i=(N_{i1}-DG_{i1})/t$. A finite polynomial calculation gives $DG+tq(1,1)=N$. In the three-vertex weighted delay graph with matrix
\[
 \begin{pmatrix}G&q\\ t(1,1)&1-D\end{pmatrix}
\]
the coefficients of $1,X,Y,XY$ contain respectively $39,35,35,35$ nonzero terms in the entries as polynomials in $t$, all positive integers; higher parameter terms vanish. The specialization $X=Y=0$ already uses the maximum delay to each destination, respectively $10,10,11$, and its graph is strongly connected with a self-loop. Number the hubs first, followed by the stage, then the auxiliary vertices in destination order and increasing distance from that destination. With this convention, sharing the suffixes gives a primitive $31\times31$ integral matrix $A_{u,v}$ for all $u,v\ge3$. The displayed factorization and Proposition~\ref{prop:elem-poly-sse} give strong shift equivalence to $B_{u,v}$ over $\Z$.

For $(u,v)=(3,3)$ and $(3,13)$ the characteristic polynomials are $z^{29}(z^2-z-11)$ and $z^{29}(z^2-z-41)$, respectively. Both realizations admit integral shift equivalences of lag $29$, with intertwiners given below. The matrix $A_{3,3}$ has $67$ nonzero entries and $I+A_{3,3}$ has integral Smith normal form $\operatorname{diag}(1^{[29]},3,3)$.

Consider also
\[
 M=\begin{pmatrix}3&5\\7&-2\end{pmatrix},\qquad
 H=\begin{pmatrix}-3&-1\\-2&-1\end{pmatrix}.
\]
Since $M=H B_{3,13}H^{-1}$ and $H\in\mathrm{GL}_2(\Z)$, the lag-$29$ intertwiners for $B_{3,13}$ give intertwiners $R_M=R_{3,13}H^{-1}$ and $V_M=HV_{3,13}$ for $M$. Integral similarity is an elementary strong shift equivalence, so $A_{3,13}$ is also strongly shift equivalent to $M$. A smaller representative for $M$ comes from the factorization
\[
 F=\begin{pmatrix}1&2&0\\0&-1&1\end{pmatrix},\quad
 G=\begin{pmatrix}1&1\\1&2\\8&0\end{pmatrix},\qquad
 FG=M,\quad GF=\begin{pmatrix}1&1&1\\1&0&2\\8&16&0\end{pmatrix}.
\]
Here $(GF)^2$ is strictly positive. Order three is minimal. Up to permutation, an order-two nonnegative representative would have the form $C=\left(\begin{smallmatrix}1&r\\s&0\end{smallmatrix}\right)$ with $rs=41$. For an integral shift equivalence let $L$ be its intertwiner with $ML=LC$. As $41$ is prime, $s\in\{1,41\}$, so $s\equiv1\pmod5$. The determinant of $L$ divides $(-41)^d$ for some $d$, hence equals $\pm41^j$ and is a nonzero square modulo five. But $Q_M(x,y)=\det((x,y)^{\mathsf T},M(x,y)^{\mathsf T})\equiv2x^2\pmod 5$ whereas $Q_M(Le_1)=\det(L)s$ is a nonzero square modulo five, a contradiction.

\paragraph{An integral forward construction.}
Take $B=\operatorname{diag}(8,J_2(-1))$, with the superdiagonal of $J_2(-1)$ equal to one. Here $p=(1-8t)(1+t)^2$ and $D=1-2t-t^2$ gives $U=(4t+14t^2+8t^3)/D$. Set $x=1+t$, $k=1-t$. In coordinates $(1,j)$ for $j=2,3$, embed the unimodular polynomial matrix
\[
 C_j=\begin{pmatrix}x(2-xk)&xk-1\\1-xk&k\end{pmatrix}.
\]
Use $P=C_2C_3(I+tke_{23})(I-tB)$ and take the mixing matrix $T$ with columns $(1-2t,t,t)^{\mathsf T},e_2-e_1,e_3-e_1$. Forming $N=DI-TP\operatorname{diag}(1,D,D)T^{-1}$, truncating the three rows of $N/D$ at degrees $8,7,7$ to define $G$, and setting $q_i=(N_{i1}-DG_{i1})/t$ gives the four-vertex delay graph $\left(\begin{smallmatrix}G&q\\ t(1,1,1)&1-D\end{smallmatrix}\right)$. For $j=2,3$, the difference of columns $j$ and $1$ of $N/D$ is $e_j-e_1-TPe_j$, of degree $4$ and $7$, respectively. Hence $DG+tq(1,1,1)=N$. The recurrence $G_n=N_n+2G_{n-1}+G_{n-2}$ for the coefficient matrices, applied up to each row cutoff with negative indices zero, gives positive coefficients in each entry precisely in degrees $1$ through $8$ for row~$1$ and $2$ through $7$ for rows~$2$ and~$3$. The maximum incoming degrees are $8,8,8,9$. The entrance weights $q_i$ to the single auxiliary stage are $84t^8+33t^9$, $3239t^7+1342t^8+t^9$ and $2982t^7+1236t^8+t^9$. Polynomial edges to a fixed destination share a deterministic suffix as above. Numbering vertices as for $A_{u,v}$ gives a primitive integral matrix $A$ of order $33$ with $102$ nonzero entries, reversed characteristic polynomial $(1-8t)(1+t)^2$ and characteristic polynomial $z^{30}(z-8)(z+1)^2$. The polynomial reduction of Section~\ref{sec:laurent} gives strong shift equivalence to $B$ over $\Z$. The integral Smith normal form of $I+A$ is $\operatorname{diag}(1^{[31]},9,0)$. The rational nullity of $(I+A)^k$ is one for $k=1$ and two for all $k\ge2$. We obtain integral intertwiners of lag $21$ as follows.

The three lag certificates ($B_{3,3}$, $B_{3,13}$, and $\operatorname{diag}(8,J_2(-1))$) admit a common formula. Write $P=U_0(I-tB)V_0$ with $U_0$ the displayed product to the left of $I-tB$ in each construction, let $r$ be the order of $B$, and let $E$ embed the hub coordinates as the first $r$ coordinates of the expanded graph. Taking $(a,d)=(12,29),(12,29),(10,21)$, respectively, put
\[
 R=\sum_{j=0}^a A^{a-j}E\,[t^j](TU_0),\qquad
 V=(E^{\mathsf T}R)^{-1}E^{\mathsf T}A^d,
\]
where the inverse is taken over $\Q$. The determinants of $E^{\mathsf T}R$ are respectively $200425553735$, $1226045344305383945$, and $788529152$. In each case direct multiplication gives an integral matrix $V$ and the four identities
\[
 AR=RB,\qquad VA=BV,\qquad RV=A^d,\qquad VR=B^d.
\]
The reconstructed pairs agree entry by entry with the tables in \path{ConcreteCertificates.lean} (Appendix~\ref{app:lean}). The Smith forms also follow by evaluating the stabilized polynomial equivalences at $t=-1$ and reducing the small matrices $I+B$ over $\Z$, while the rational nullities follow from invariance of nonzero Jordan blocks under rational shift equivalence.

\paragraph{A nonfield example with repeated primary blocks.}
A further concrete certificate is over $S=\Z[\sqrt 2,1/2]$, a dense nonfield: reducing modulo~$3$ yields the nonzero quotient $\F_3[x]/(x^2-2)$, so $3$ is not invertible in~$S$. With $u=\sqrt2$, put $f=z^2-u$ and $Q=z^2 f^2(z^3-1)-2f-2z$, and form the $17\times17$ block companion matrix
\[
 B=\operatorname{Comp}(Q)\oplus\operatorname{Comp}(f^2)
       \oplus\operatorname{Comp}(f)\oplus\operatorname{Comp}(f),
\]
using companion matrices with ones on the subdiagonal and the negated lower coefficients in ascending order in the last column. To specify the $20\times20$ primitive matrix $A$ explicitly (in the row-source convention, with standard column vectors $e_0,\ldots,e_{19}$), take the path $0\to1\to2\to3\to4\to5$ and the cycle $0\to6\to7\to0$; for $i\in\{8,12,16,18\}$ add $5\to i\to i+1\to i$, giving weight $u$ to the last edge; for $i\in\{8,12\}$ also add $i\to i+2\to i+3\to i+2$ and $i+2\to0$, giving weight $u$ to $i+3\to i+2$; and for $i\in\{16,18\}$ add $i\to0$. All other listed edges have weight~$1$ and unlisted entries vanish. This graph is strongly connected with cycles of lengths~$2$ and~$3$, hence $A$ is primitive. Writing $K_r(v)=(v,Av,\ldots,A^{r-1}v)$ and $w=e_3+e_{11}+e_{15}+e_{17}+e_{19}-e_0$, concatenate the blocks
\[
 K_9(f(A)^2A^3e_0),\quad K_4(Q(A)A^3e_{10}),\quad
 K_2(e_{16}-e_8),\quad K_2(e_{18}-e_8),\quad (A^2w,Aw,w)
\]
to form $P\in M_{20}(S)$. Direct multiplication gives $AP=P(B\oplus J_3(0))$, and elimination (via a denominator-cleared PLU identity over $\Z[\sqrt2]$) gives $\det P=2^{28}\in S^\times$. With $E=\binom{I_{17}}{0}$, the matrices $(PE,B^3E^{\mathsf T}P^{-1})$ satisfy all four lag-three shift-equivalence identities over $S$, while similarity and deleting the nilpotent block $J_3(0)$ give strong shift equivalence over $S$. Since $f$ has simple roots and $Q(r)=-2r\ne0$ at each complex root $r$ of $f$, the three companion blocks for $f^2,f,f$ produce exact Jordan block lengths $2,1,1$ at each root $r$ (equivalently $\dim_{\C}\ker((M-rI)^1)=3$ and $\dim_{\C}\ker((M-rI)^k)=4$ for all $k\ge2$ and both $M\in\{A,B\}$). Expanding $-tp'(t)/p(t)$ for $p(t)=t^{17}Q(1/t)f(1/t)^4$ gives the first seven traces $0,12\sqrt2,3,24,0,3+24\sqrt2,14$.

\paragraph{A two-hub, two-stage Laurent chain certificate.}
To illustrate the multi-hub, multi-stage reduction of Section~\ref{sec:laurent} explicitly, set
\[
 W_{23}(t)=\begin{pmatrix}
 t^2&2t&2t^2+t^3&t^2+t^3\\
 0&t^3&t^3&3t+t^4\\
 t&t^2&t^2&0\\
 0&0&t&t^2+t^3
 \end{pmatrix},\qquad
 C_{23}(t)=\begin{pmatrix}1-t^2&-t\\ t&1\end{pmatrix}.
\]
Let $G$ be the leading $2\times2$ block of $W_{23}$, let $b_1,b_2$ be the top two entries of columns~$3$ and~$4$ respectively, and set $d_1=1-t^2$, $d_2=1-t^2-t^3$, $D=d_1d_2$, and
\[
 P_{23}(t)=C_{23}(t)^{-1}\left(I-G-\left(\frac{tb_1}{d_1}+\frac{t^2b_2}{D}\right)(1,t)\right)C_{23}(t)\operatorname{diag}(D,1),
\]
which is polynomial since $(1,t)C_{23}(t)=(1,0)$. Subdividing each monomial $ct^k$ of $W_{23}$ into a fresh path of weights $c,1,\ldots,1$ in row-major order and increasing degree introduces $19$ internal vertices and yields a $23\times23$ primitive integral matrix $A$ with $\min_{i,j}(A^{11})_{ij}=8$ (so $A^{11}>0$). Eliminating the $19$ internal path vertices over $\Z[t]$ yields exact matrices $U_{\mathrm{sub}},V_{\mathrm{sub}}\in\mathrm{SL}_{23}(\Z[t])$ satisfying $U_{\mathrm{sub}}(I-tA)V_{\mathrm{sub}}=(I-W_{23}(t))\oplus I_{19}$. In the Laurent elimination of Section~\ref{sec:laurent}, replacing $Z_2$ by $t^2W$ contributes $t^2$ to $\det R$, normalizing the two successive pivots $-t$ contributes $t^{-2}$ to $\det L$, and the final column permutation $(Y_1,Y_2,Z_1,W)\mapsto(W,Y_2,Y_1,Z_1)$ is even, giving exact multipliers $L,R\in M_4(\Z[t,t^{-1}])$ with $\det L=t^{-2}$, $\det R=t^2$, $L(I-W_{23}(t))R=(C_{23}(t)P_{23}(t))\oplus I_2$, $\det C_{23}=1$, and $\det(I-tA)=\det P_{23}(t)$. With indices starting at zero, the minimum is attained at $(15,17)$.

The construction of Sections~\ref{sec:scalar}--\ref{sec:laurent} gives existence in all dimensions. The quantitative bound in Proposition~\ref{prop:quadratic-size} concerns the integral quadratic case.

\section*{Acknowledgements}

This work was partially supported by the Fundamental and Interdisciplinary Disciplines Breakthrough Plan of the Ministry of Education of China (No.\ JYB2025XDXM118) and the National Natural Science Foundation of China under Grant Nos.\ 92464301 and U25A6023.

The authors acknowledge the use of AI tools for exploratory discussions, language refinement, and assistance with the Lean~4 formalization during the preparation of this work.

\appendix\section{The formal development}\label{app:lean}

\paragraph{Source and verification.}
The \href{https://github.com/intern233/generalized-spectral-conjecture/tree/aaf173081907823491d11dd5ec3c7cd6a3609144}{source snapshot} \cite{GSC26} uses Lean~4.33.1 and Mathlib at commit \texttt{0df444a3}. The theorem \path{theorem_1_1_iff} in \href{https://github.com/intern233/generalized-spectral-conjecture/blob/aaf173081907823491d11dd5ec3c7cd6a3609144/GeneralizedSpectralConjecture/Necessity.lean#L1600-L1626}{\path{Necessity.lean}} states the two equivalences in Theorem~\ref{thm:main}. In \path{MainTheorem.lean} the same primitive matrix witnesses both. The tables list all $38$ declarations in \texttt{Generalized\allowbreak Spectral\allowbreak Conjecture.\allowbreak PaperStatements}.

With dependencies installed, run \texttt{python3} \path{tools/verify_release.py} at the project root. It checks sources, builds the project, compares all $38$ types with Lean restatements by definitional equality, audits axiom dependencies and replays project proofs with \path{leanchecker}. Across $18$ modules the audit found only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} as axioms. The \href{https://github.com/intern233/generalized-spectral-conjecture/blob/aaf173081907823491d11dd5ec3c7cd6a3609144/docs/validation-2026-12-30.json}{verification record} gives the versions, source hashes and results.

Check the two extra theorems with \texttt{lake env lean} \href{https://github.com/intern233/generalized-spectral-conjecture/blob/aaf173081907823491d11dd5ec3c7cd6a3609144/extra/ExactExtras.lean}{\path{extra/ExactExtras.lean}} after building at the repository root. In the Hexagon archive, build in \path{anc/project/} and run \texttt{lake env lean} \path{../extra/ExactExtras.lean} there.

\setlength{\tabcolsep}{4pt}\raggedbottom\smallskip

\noindent\begin{tabular}{p{0.172\textwidth}p{0.50\textwidth}p{0.268\textwidth}}
\multicolumn{3}{l}{Section~\ref{sec:introduction} (The realization problem)}\tabularnewline
\hline
\raggedright Statement & \raggedright Lean declarations & \raggedright Module / relation\tabularnewline
\hline
\raggedright Definitions & \raggedright \path{IsPrimitive}, \path{IsPrimitiveInt}, \path{ShiftEquivalent}, \path{StrongShiftEquivalent}, \path{HasDominantSimplePositiveEigenvalue}, \path{HasDominantSimplePositiveEigenvalueInt}, \path{DenseTraceCondition}, \path{IntegerTraceCondition}, \path{SubringIntegerTraceCondition} & \raggedright \path{Defs.lean}; core definitions\tabularnewline
\raggedright Theorem~\ref{thm:main} (sufficiency) & \raggedright \path{PaperStatements.theorem_1_1_sufficiency}, \path{PaperStatements.theorem_1_1_integer_sufficiency} & \raggedright \path{MainTheorem.lean} (weak \& strong GSC)\tabularnewline
\raggedright Theorem~\ref{thm:main} (necessity \& iff) & \raggedright \path{PaperStatements.theorem_1_1_necessity}, \path{PaperStatements.theorem_1_1_iff}, \path{PaperStatements.theorem_1_1_integer_iff} & \raggedright \path{Necessity.lean} (Perron--Frobenius \& M\"obius)\tabularnewline
\hline
\end{tabular}

\smallskip
\noindent\begin{tabular}{p{0.172\textwidth}p{0.50\textwidth}p{0.268\textwidth}}
\multicolumn{3}{l}{Section~\ref{sec:scalar} (Scalar renewal series)}\tabularnewline
\hline
\raggedright Statement & \raggedright Lean declarations & \raggedright Module / relation\tabularnewline
\hline
\raggedright Proposition~\ref{prop:scalar-renewal} & \raggedright \path{PaperStatements.proposition_2_1_dense}, \path{PaperStatements.proposition_2_1_integer} & \raggedright \path{ScalarRenewal.lean} (dense \& $\Z$)\tabularnewline
\raggedright Lemma~\ref{lem:scalar-peeling} & \raggedright \path{PaperStatements.lemma_2_2_scalar_peeling} & \raggedright \path{ScalarRenewal.lean}\tabularnewline
\hline
\end{tabular}

\smallskip
\noindent\begin{tabular}{p{0.172\textwidth}p{0.50\textwidth}p{0.268\textwidth}}
\multicolumn{3}{l}{Section~\ref{sec:normalization} (Polynomial normalization of a matrix pencil)}\tabularnewline
\hline
\raggedright Statement & \raggedright Lean declarations & \raggedright Module / relation\tabularnewline
\hline
\raggedright Subring dichotomy \& $\mathcal A_r(S)$ & \raggedright \path{SubringDichotomy}, \path{HolomorphicRing}, \path{DenseNormalization} & \raggedright support modules (dense case \& Cauchy truncation)\tabularnewline
\raggedright Proposition~\ref{prop:polynomial-normalization} & \raggedright \path{PaperStatements.proposition_3_1_polynomial_normalization_seq}, \path{PaperStatements.proposition_3_1_polynomial_normalization} & \raggedright \path{IntegerNormalization.lean}; convergence \& $\varepsilon$-form\tabularnewline
\raggedright Lemma~\ref{lem:integer-unit-interpolation} & \raggedright \path{PaperStatements.lemma_3_2_integer_unit_interpolation_pointSet}, \path{PaperStatements.lemma_3_2_integer_unit_interpolation_openUnitDisk}, \path{PaperStatements.lemma_3_2_integer_unit_interpolation} & \raggedright \path{IntegerInterpolation.lean}; point-set jets, open disk $\mathbb{D}$ \& $\mathcal{A}_r(\Z)$\tabularnewline
\raggedright Lemma~\ref{lem:integer-two-entry} & \raggedright \path{PaperStatements.lemma_3_3_integer_two_entry} & \raggedright \path{IntegerNormalization.lean}\tabularnewline
\hline
\end{tabular}

\smallskip
\noindent\begin{tabular}{p{0.172\textwidth}p{0.50\textwidth}p{0.268\textwidth}}
\multicolumn{3}{l}{Sections~\ref{sec:mixing}--\ref{sec:laurent} (Mixing, shared auxiliary vertices, and presentation preservation)}\tabularnewline
\hline
\raggedright Statement & \raggedright Lean declarations & \raggedright Module / relation\tabularnewline
\hline
\raggedright Lemma~\ref{lem:graph-mixing} & \raggedright \path{PaperStatements.lemma_4_1_graph_mixing_eventually}, \path{PaperStatements.lemma_4_1_graph_mixing} & \raggedright \path{GraphAssembly.lean}; eventual bound \& witness\tabularnewline
\raggedright Lemma~\ref{lem:graph-assembly} & \raggedright \path{PaperStatements.lemma_5_1_graph_assembly_abstract}, \path{PaperStatements.lemma_5_1_graph_assembly} & \raggedright \path{GraphAssembly.lean}; coefficient conditions \& bundled\tabularnewline
\raggedright Proposition~\ref{prop:graph-module} & \raggedright \path{PaperStatements.proposition_6_1_graph_module_privatePath}, \path{PaperStatements.proposition_6_1_graph_module} & \raggedright \path{MainTheorem.lean}; private-path \& shared-suffix (same-order \path{GraphMixingData})\tabularnewline
\raggedright Lemma~\ref{lem:graph-SE} & \raggedright \path{PaperStatements.lemma_6_2_shiftEquivalent_of_dimModule} & \raggedright \path{ShiftEquivAlgebra.lean}\tabularnewline
\raggedright Proposition~\ref{prop:elem-poly-sse} & \raggedright \path{PaperStatements.strongShiftEquivalent_of_elemPolyEquiv} & \raggedright \path{StrongShiftEquiv.lean}; block companions\tabularnewline
\hline
\end{tabular}

\smallskip
\noindent\begin{tabular}{p{0.172\textwidth}p{0.50\textwidth}p{0.268\textwidth}}
\multicolumn{3}{l}{Section~\ref{sec:quadratic-direct} (Direct quadratic proof and size bound)}\tabularnewline
\hline
\raggedright Statement & \raggedright Lean declarations & \raggedright Module / relation\tabularnewline
\hline
\raggedright Proposition~\ref{prop:quadratic-direct} & \raggedright \path{PaperStatements.proposition_7_1_quadratic_direct} & \raggedright \path{QuadraticDirect.lean}\tabularnewline
\raggedright Proposition~\ref{prop:quadratic-size} & \raggedright \path{PaperStatements.proposition_7_2_quadratic_size_bound}, \path{PaperStatements.proposition_7_2_quadratic_asymptotic_bound} & \raggedright \path{QuadraticDirect.lean}; $\le 9L+27$ \& $O(\sqrt{b}\log(2b))$\tabularnewline
\hline
\end{tabular}

\smallskip
\noindent\begin{tabular}{p{0.172\textwidth}p{0.50\textwidth}p{0.268\textwidth}}
\multicolumn{3}{l}{Section~\ref{sec:examples} (Exact examples and realization certificates)}\tabularnewline
\hline
\raggedright Statement & \raggedright Lean declarations & \raggedright Module / relation\tabularnewline
\hline
\raggedright Proposition~\ref{prop:family} & \raggedright \path{PaperStatements.proposition_8_1_order_three_family}, \path{PaperStatements.proposition_8_1_order_three_all_mod3} & \raggedright \path{Examples.lean}. For $h=9q+5$ the nonzero eigenvalues are irrational. The order bounds extend to all positive $h\equiv2\pmod3$.\tabularnewline
\raggedright Proposition~\ref{prop:rank-two-trace} & \raggedright \path{PaperStatements.proposition_8_2_rank_two_trace_bound} & \raggedright \path{Examples.lean}; $M\le d+2\le\operatorname{tr}B+2$\tabularnewline
\raggedright 1993 matrix $B_0$ & \raggedright \path{PaperStatements.example_bh1993_optimal_order4} & \raggedright \path{Examples.lean}; optimal order-$4$ ($\min(A_0^3)=2$)\tabularnewline
\raggedright Proposition~\ref{prop:minimum-four} & \raggedright \path{PaperStatements.proposition_8_3_minimum_order_four_family} & \raggedright \path{Examples.lean}; explicit $X,Y$ \& lag-$2$ equations\tabularnewline
\raggedright Benchmark $M$ (order $3$) & \raggedright \path{PaperStatements.example_M_optimal_order3} & \raggedright \path{Examples.lean}; optimal order-$3$ certificate\tabularnewline
\raggedright Uniform family $B_{u,v}$ & \raggedright \path{PaperStatements.example_uniform_family_order31}, \path{PaperStatements.example_B33_order31_lag29}, \path{PaperStatements.example_B313_order31_lag29}, \path{PaperStatements.example_M_order31_from_family} & \raggedright \path{ConcreteCertificates.lean}. Lag $29$ for $B_{3,3}$, $B_{3,13}$ and $M$. $A_{3,3}$ has $67$ nonzeros. Smith form of $I+A_{3,3}$.\tabularnewline
\raggedright Forward $\operatorname{diag}(8,J_2(-1))$ & \raggedright \path{PaperStatements.example_forward_diag8_J2_order33} & \raggedright \path{ConcreteCertificates.lean}. Lag $21$, Smith form of $I+A$ and nullities of $(I+A)^k$.\tabularnewline
\raggedright Nonfield $\Z[\sqrt{2},1/2]$ & \raggedright \path{PaperStatements.example_nonfield_Z_sqrt2_half_order20} & \raggedright \path{ConcreteCertificates.lean}; order-$20$ (Jordan blocks $2,1,1$)\tabularnewline
\raggedright Two-hub Laurent chain & \raggedright \path{PaperStatements.example_laurent_two_hub_two_stage_order23} & \raggedright \path{ConcreteCertificates.lean}; order-$23$ ($A^{11}>0$, $\det C_{23}=1$)\tabularnewline
\hline
\end{tabular}

\medskip
\noindent\textit{Reading the statements.}
For necessity the formal proof uses traces and interpolation to compare nonzero spectra. For sufficiency over $\Z$ when $\rho=1$, it uses the implication from shift equivalence to strong shift equivalence proved in \path{ShiftEquivAlgebra.lean}. In Lemma~\ref{lem:integer-two-entry} the formal predicate admits invertible constant matrices as generators, and the proof uses row additions and signed interchanges. Lemmas~\ref{lem:graph-mixing} and~\ref{lem:graph-assembly} use the scalar data of Proposition~\ref{prop:scalar-renewal}.

\noindent\textit{Explicit witnesses.}
The matrices $A_{u,v}$ and the order-$33$ realization are \path{fam31Mat} and \path{fwd33Mat}, with vertex orders specified by \path{fam31VertMap} and \path{fwd33VertMap}. The public theorems verify the lag identities for the stored matrices $R,V$. The additional theorem \path{GSCIndependent.hub_determinants} computes the three determinants of $E^{\mathsf T}R$ on those tables. In the order-$20$ example the theorem asserts existence, and the proof supplies explicit matrices. In the order-$23$ example the public theorem gives $A^{11}>0$ and the two presentation identities. The additional theorem \path{GSCIndependent.minimum_eleven} proves that every entry of $A^{11}$ is at least eight and that the entry at $(15,17)$ equals eight.

\noindent\textit{Supplementary computations.}
The scripts \href{https://github.com/intern233/generalized-spectral-conjecture/blob/aaf173081907823491d11dd5ec3c7cd6a3609144/extra/bridge.py}{\path{extra/bridge.py}} and \href{https://github.com/intern233/generalized-spectral-conjecture/blob/aaf173081907823491d11dd5ec3c7cd6a3609144/extra/witnesses.py}{\path{extra/witnesses.py}} compare the reconstruction formulas for the order-$31$ and order-$33$ examples and the constructions of orders $20$ and $23$ with the Lean tables. The project directory \path{supplementary/checks/} contains further exact and numerical tests. These computations are separate from the Lean proofs.

% Keep the author contact blocks together on the final page.
\AddToHook{cmd/addresses/before}{\setlength{\bigskipamount}{4pt plus 1pt minus 1pt}}

\end{document}